\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Positivity of the fundamental solution for a two-term Caputo diffusion-wave equation},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Fundamental solutions, positivity and subordination for fractional evolution equations},
  pdfkeywords={Caputo derivatives, diffusion-wave equation, complete monotonicity, cosine families}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\I}{\mathcal I}
\newcommand{\Rr}{\operatorname{Re}}
\newcommand{\Imr}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pos}{\mathcal P}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\mi}{\mu_{\!*}}
\newcommand{\one}{\mathbf 1}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries Positivity of the fundamental solution for a\\[2pt]two-term Caputo diffusion--wave equation\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
Corresponding author: \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
We determine when the fundamental solution of the one-dimensional Cauchy problem with Caputo derivatives of orders $1<\alpha<2$ and $0<\beta\le1$ is nonnegative. Our criterion consists of countably many strict inequalities, each a finite sum involving only the two orders. On every ray $\beta=r\alpha$ with $0<r<1/2$, positivity persists beyond the order at which the square root of the time symbol ceases to be a Bernstein function. We prove that the two thresholds are locally Lipschitz and determine the Cauchy threshold at both ends of the interval of ratios. As $r$ tends to zero, the first loss of positivity occurs at points escaping to infinity. Near $r=1/2$ it occurs at a unique nondegenerate zero in the positive quadrant. The expansion there excludes any finite Boolean combination of polynomial inequalities with real algebraic coefficients. We also determine the optimal norm bound for subordination of contractive cosine families.
\end{abstract}
\par
\smallskip
{\small\noindent\textbf{Acknowledgments.} Daniel Kmita was financed in part by the Coordena\c c\~ao de Aperfei\c coamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par}

\section{Introduction}\label{sec:intro}

Consider the Cauchy problem on the real line
\begin{equation}\label{eq:pde}
 \begin{aligned}
 {}^CD_t^\alpha G_c+c\,{}^CD_t^\beta G_c&=\partial_x^2G_c,
   &&x\in\RR,\quad t>0,\\
 G_c(\cdot,0)&=\delta_0,\qquad \partial_t G_c(\cdot,0)=0,
 \end{aligned}
\end{equation}
where $1<\alpha<2$, $0<\beta\le1$, $c>0$ and both derivatives are taken in the sense of Caputo. At each positive time $G_c$ has spatial integral one. When is $G_c(\cdot,t)$ a probability density for every $t>0$?

For $\alpha-\beta\le1$, Bazhlekova and Bazhlekov \cite{BB} proved positivity for both the Cauchy and the signaling problems. Immediately before their Theorem~2.2 they asked whether this restriction is necessary for the three signs of the propagation function in their equation~(17). The distinction between the two problems becomes essential when $\alpha-\beta>1$. The signaling kernel may change sign while the Cauchy kernel remains strictly positive. We give an exact test for Cauchy positivity, quantify the separation of the two regions and describe how the Cauchy kernel first changes sign.

Write $\Pos$ for the set of pairs $(\alpha,\beta)$ for which $G_c(x,t)\ge0$ for all $x\in\RR$ and $t>0$. A dilation removes $c$, as shown in Section~\ref{sec:kernel}. Put $\NN=\{1,2,\ldots\}$ and define
\[
 h(s)=\sqrt{s^\alpha+s^\beta},\qquad
 f_{n,k}(s)=\frac{h(s)}{s}\left(\frac{k}{k+h(s)}\right)^n,\qquad s>0.
\]
\begin{theorem}\label{simple}
A pair $(\alpha,\beta)$ belongs to $\Pos$ if and only if
\begin{equation}\label{sum}
 S_n(j,k):=\sum_{\ell=0}^n(-1)^\ell\binom n\ell
 f_{n,k}\!\left(j+\frac{j\ell}{n}\right)>0
 \qquad(n,j,k\in\NN).
\end{equation}
It suffices to take $n=2^m$, $m=0,1,\ldots$, and $1\le j,k\le n^2$. If $(\alpha,\beta)\notin\Pos$, then for every sufficiently large integer $n$ at least one sum on this grid is strictly negative.
\end{theorem}

For rational orders every sum is real algebraic. One failed inequality excludes positivity. Even a kernel with zeros gives strict inequalities, since the sums are positive multiples of averages with weights that are strictly positive throughout the open quadrant.

\subsection{Earlier results and the two thresholds}
Mainardi \cite{Mainardi} studied the Cauchy and signaling kernels for a single time order. Kemppainen \cite{Kemp} characterized positivity for one time order and a fractional spatial operator in arbitrary dimension. In one dimension Gorenflo, Luchko and Stojanovi\'c \cite{GLS} proved positivity for distributed time orders supported in $[1,2]$ and asked about more general supports. Here the distribution has two atoms, one possibly below one.

To explain the role of the gap between the orders, take $c=1$ and $x>0$. The Laplace transforms in time of twice the Cauchy kernel and of the signaling kernel are, respectively,
\begin{equation}\label{eq:two}
 \frac{h(s)}s e^{-xh(s)}\qquad\text{and}\qquad e^{-xh(s)} .
\end{equation}
A nonnegative smooth function $f$ on $(0,\infty)$ is completely monotone if $(-1)^nf^{(n)}\ge0$ for every $n\ge0$. A nonnegative function with completely monotone derivative is a Bernstein function. By the Bernstein representation and composition theorems \cite[Chapters~1 and~3]{SSV}, the second expression in \eqref{eq:two} is completely monotone for every $x>0$ precisely when $h$ is Bernstein. This suffices for complete monotonicity of the first, since $h(s)/s$ is then completely monotone as well.

Bazhlekova and Bazhlekov \cite[Proposition~2.1 and Theorems~2.2 and~3.1]{BB} used the stronger property that $h$ is a complete Bernstein function. For two atoms this property holds exactly for $\alpha-\beta\le1$. Indeed, for a larger gap the simple zero of $z^\alpha+z^\beta$ at $\exp(\ii\pi/(\alpha-\beta))$ prevents a holomorphic square root on the slit plane. See also Bazhlekova \cite[\S7.1, Example~7.1]{BazhThesis} for this observation and the corresponding discussion of continuous distributions. Related sufficient conditions for subordination and positivity in equations with memory appear in \cite{Bazh,Gorska}. We separate the two conditions in \eqref{eq:two} by estimating their inverses.

For $0<r<1/2$ define
\begin{align*}
 A(r)&=\sup\{a\in(1,2):(a,ra)\in\Pos\},\\
 B(r)&=\sup\{a\in(1,2):s\mapsto(s^a+s^{ra})^{1/2}\text{ is Bernstein}\}.
\end{align*}
Put $a_0(r)=1/(1-r)$ and $U(r)=(1+r+\sqrt{2r})/(1+r^2)$.
\begin{theorem}\label{reg}
For every $0<r<1/2$ the orders yielding nonnegative Cauchy and signaling kernels on $\beta=r\alpha$ are $(1,A(r)]$ and $(1,B(r)]$, respectively. Both thresholds are locally Lipschitz on $(0,1/2)$, and
\begin{equation}\label{eq:gaps}
 a_0(r)<B(r)<A(r)<U(r)<2 .
\end{equation}
The Cauchy kernel is strictly positive for $1<\alpha<A(r)$. If $\beta/\alpha\ge1/2$, every admissible pair gives both nonnegative kernels.
\end{theorem}

The strict bound $a_0(r)<B(r)$ answers the necessity question in \cite{BB} in the negative on every ray $0<r<1/2$. Corollary~\ref{cor:signal} gives the exact range of the three simultaneous signs. The additional interval $(B(r),A(r)]$ admits probability subordination of cosine families even though the signaling kernel changes sign.

Two specific pairs beyond the gap, $(3/2,2/5)$ and $(11/10,1/20)$, were identified in the public record \cite[APP-0058]{Pudim}. Salazar \cite[\S6.2 and Appendix~A.2]{Salazar} describes the verification of positivity for these examples as pending. Our proof uses neither example. It treats all admissible pairs and distinguishes the two positivity thresholds.

\subsection{The two ends of the boundary}
For $s,\tau>0$ consider the inequality
\begin{equation}\label{vertical}
 \Rr h(s+\ii\tau)\ge h(s).
\end{equation}
This necessary condition for Cauchy positivity follows directly from the modulus bound for a Laplace transform. We call equality in \eqref{vertical} at a positive frequency a \emph{vertical contact}. A \emph{finite contact} is a zero of $G_c$ at $x,t>0$ for an order pair on the boundary. These contacts occur at opposite ends of the boundary.

Let
\begin{equation}\label{eq:lambda}
 L(y)=\tfrac12\log(1+y^2),\qquad D(y)=y\arctan y-L(y),\qquad
 \lambda_0=\max_{y>0}\frac{D(y)^2}{y^2 L(y)}.
\end{equation}
\begin{theorem}\label{lowermain}
As $r\downarrow0$ one has
\begin{equation}\label{eq:small}
 B(r)-1\sim r\log(1/r),\qquad
 A(r)=1+\frac{\sqrt r}{\sqrt{\lambda_0}}+
 \frac{\lambda_0-\lambda_1}{2\lambda_0^2}\,r+O(r^{3/2}),
\end{equation}
where $\lambda_1$ is given by \eqref{eq:l1}. The function $u\mapsto A(u^2)$ for $u>0$ extends real analytically across zero. For all sufficiently small $r>0$, condition \eqref{vertical} is equivalent to membership in $\Pos$ along the ray $\beta=r\alpha$. At $\alpha=A(r)$ there is a unique vertical contact, and $G_c(x,t)>0$ for every $x\in\RR$ and $t>0$.
\end{theorem}

In particular $(A(r)-1)/(B(r)-1)\to\infty$. The first two coefficients of $A(r)-1$ are approximately $1.21621$ and $0.86979$. As the order decreases to $A(r)$ from above, any sequence of nonpositive points escapes to infinity in a single direction, described in Corollary~\ref{cor:escape}.

At the wave endpoint set $\ell=1-2r$ and $\mi=47/24+\pi^2/3$.
\begin{theorem}\label{main}
For $r<1/2$ sufficiently close to $1/2$, the function $A$ is real analytic, and
\begin{equation}\label{eq:wave}
 A(r)=2-\ell^2+\sqrt2\,\ell^{5/2}-(\mi-1)\ell^3+O(\ell^{7/2}).
\end{equation}
The extension $A(1/2)=2$ is smooth in $\sqrt\ell$. In $r$ it is $C^{2,1/2}$ near $1/2$ and belongs to no $C^{2,\gamma}$ with $\gamma>1/2$. At the critical order \eqref{vertical} is strict and there is exactly one finite contact in the positive quadrant. The Hessian in $(x,t)$ at this point is positive definite. Increasing the order slightly along the ray produces one bounded negative component in that quadrant, with a smooth simple closed boundary.
\end{theorem}

The powers $\ell^{5/2}$ and $\ell^3$ in \eqref{eq:wave} yield two obstructions to finite descriptions of $\Pos$.
\begin{theorem}\label{nogo}
Even locally near $(2,1)$ on the side $\alpha-\beta>1$, $\Pos$ admits neither of the following descriptions.
\begin{enumerate}
\item A finite system of simultaneous strict or weak sign inequalities for functions real analytic at $(2,1)$, with arbitrary real coefficients.
\item A finite Boolean combination of polynomial sign conditions with real algebraic coefficients. The same holds for analytic germs at $(2,1)$ with real algebraic Taylor coefficients.
\end{enumerate}
\end{theorem}
The first assertion rules out any finite subcollection of \eqref{sum}, since its summands are analytic in the orders near $(2,1)$. The second assertion includes tests by cases using arithmetic and real radicals with algebraic constants. It leaves open Boolean combinations with arbitrary real coefficients. The distinction between a simultaneous system and a Boolean combination matters in the first assertion.

\subsection{Proof outline}
The proof of Theorem~\ref{simple} pairs a gamma average in space with a finite difference in the Laplace variable. The time average is a Gaver functional \cite{Gaver}, with the evaluation time chosen on a grid. The two averages concentrate simultaneously. In Section~\ref{sec:order} we vary the orders by composing their symbols with a flow of Bernstein functions. This gives a comparison across rays. A separate estimate on the vertical inversion contour confines all possible zeros to a cone. When \eqref{vertical} is strict, the estimate reduces positivity to a compact set. This proves the strict separation of the thresholds and identifies the possible contacts. Sections~\ref{sec:osc} and~\ref{sec:cos} treat sign changes and cosine families.

The proofs at the endpoints use different scalings. Near $(2,1)$ we first expand the kernel about a delayed observation time. The leading term has a double zero. To decide whether the expansion governs the sign globally, we split a signed density in the Laplace exponent into three parts. Only the middle part can be negative, and its convolution powers of order at least two are positive measures. A concentration estimate for the small jumps then confines every possible zero to the interval where the expansion applies. Section~\ref{sec:wave} uses this localization to prove Theorems~\ref{main} and~\ref{nogo}.

Near $(1,0)$ the relevant scale is $\beta\asymp(\alpha-1)^2$. In Section~\ref{sec:lower} we determine the curve where \eqref{vertical} first becomes an equality. At large spatial scales two maxima of the real part of the phase can contribute to the inverse. A comparison of the two complex Gaussian integrals gives strict positivity. At bounded scales the limit is a bilateral Laplace inverse. Its positivity at the critical parameter is the content of Theorem~\ref{sign}. The proof in Appendices~\ref{sec:mom} and~\ref{sec:contour} first restricts the location of a possible last zero by moments and then rules it out by deforming the inversion contour.

\section{The Cauchy kernel and the finite sums}\label{sec:kernel}

For $m-1<\rho<m$ the Caputo derivative of a sufficiently regular scalar function $v$ is
\[
 {}^CD_t^\rho v(t)=\frac{1}{\Gamma(m-\rho)}
 \int_0^t(t-u)^{m-\rho-1}v^{(m)}(u)\,\dd u .
\]
At $\rho=1$ we use the usual derivative. For the fundamental solution we use the distributional formulation in space and the Laplace transform in time. In particular the Fourier--Laplace transform determined by \eqref{eq:pde} is
\[
 \int_0^\infty e^{-st}\int_{\RR}e^{-\ii \xi x}G_c(x,t)\,\dd x\,\dd t
 =\frac{s^\alpha+c s^\beta}{s(s^\alpha+c s^\beta+\xi^2)} .
\]
All complex powers and logarithms below use their principal branches unless a continuation is specified. We write $f\lesssim g$ for $f\le Cg$ with a constant uniform over the indicated parameters, and $f\asymp g$ for two such bounds in opposite directions.

Write $p=\alpha/2$, $b=\beta/2$, $d=\alpha-\beta$ and $G=G_1$. Inverting the spatial Fourier transform gives
\begin{equation}\label{trans}
 \widetilde G_c(x,s)=\frac{h_c(s)}{2s}e^{-|x|h_c(s)},\qquad
 h_c(s)=\sqrt{s^\alpha+c s^\beta}.
\end{equation}
For $a=c^{1/d}$ we have $G_c(x,t)=a^pG(a^p x,at)$, so it suffices to prove the result for $c=1$. The kernel is even in $x$, continuous for $t>0$, and satisfies
\begin{equation}\label{unif}
 |G(x,t)|\le M(t^{-p}+t^{-b})\le 2M(1+t^{-1}) .
\end{equation}
Here the estimates are locally uniform in the orders. For details, on $|\arg z|\le\phi$ with $\pi/2<\phi<\pi/\alpha$ the principal branch satisfies $|\arg h(z)|\le p\phi<\pi/2$ and $|h(z)|\le |z|^p+|z|^b$. Use the inverse Laplace contour running inward on the lower ray to radius $1/t$, along the arc through the positive axis, and outward on the upper ray. Absolute integration and the substitution $w=tz$ give \eqref{unif}. With any fixed positive radius the same contour gives continuity by dominated convergence and smoothness for $x,t>0$. The inversion is verified by Laplace transformation and Cauchy's formula, since $h(z)/z=O(|z|^{p-1})$ at infinity.

\step{Mass and decay}
The contour can be taken at any radius $R>0$. On its rays and arc,
$\Rr h(z)\ge c_0(|z|^p+|z|^b)$, by projecting the two powers onto their angular bisector and using $p\phi<\pi/2$. Hence
\begin{equation}\label{dec}
 |G(x,t)|\le C_R(1+t^{-p}+t^{-b})\,e^{Rt-\gamma_R|x|},
 \qquad \gamma_R=c_0(R^p+R^b).
\end{equation}
The total spatial mass is one by integration of \eqref{trans} and uniqueness. For fixed $x>0$ the kernel is real analytic in time, and for fixed $t>0$ its restriction to $x\ge0$ extends to an entire function of $x$ by the same contour. For any $\omega\ge0$, choosing $R$ large gives exponential spatial moments at every time.

The initial conditions in \eqref{eq:pde} also follow from this contour. For $0<t\le1$ and $j=0,1,2$, differentiation at a fixed radius followed by deformation to radius $1/t$ gives
\[
 |\partial_t^jG(x,t)|\le C_j t^{-p-j}e^{-c_0 |x|t^{-p}} .
\]
For a test function $\varphi$ subtract $\varphi(0)+x\varphi'(0)$ in the spatial integral, using evenness and the mass identity. Taylor's inequality then gives
\[
 \left|\partial_t^j\big(\langle G(\cdot,t),\varphi\rangle-\varphi(0)\big)\right|
 \le C_\varphi t^{\alpha-j}.
\]
In particular the first derivative tends to zero and the second is integrable at zero. The Laplace transform rule for both Caputo derivatives is therefore valid after testing in space.

For $x>0$ the signaling transform $e^{-xh_c(s)}$ also has a continuous inverse for $t>0$, by the same contour. This impulse response is the signaling kernel. Its transform is positive at every real $s>0$, so a negative value forces a positive value at another time.

\begin{proof}[Proof of Theorem~\ref{simple}]
Equation \eqref{trans} and integration against $x^{n-1}e^{-kx}$ give, for $s>0$,
\[
 \frac{h(s)}s\left(\frac{k}{k+h(s)}\right)^n
 =\frac{2k^n}{(n-1)!}\int_0^\infty\int_0^\infty
 x^{n-1}e^{-kx-st}G(x,t)\,\dd x\,\dd t .
\]
All integrals converge absolutely by the first bound in \eqref{unif}. Applying the binomial formula in \eqref{sum} replaces $e^{-st}$ by
\[
 e^{-jt}(1-e^{-jt/n})^n.
\]
This weight is strictly positive on $(0,\infty)$. Thus $G\ge0$ implies strict positivity of every sum, since \eqref{trans} excludes the identically zero kernel.

Let $X$ and $U$ be independent, with $X$ gamma distributed with shape $n$ and rate $k$, and $U$ beta distributed with parameters $n,n+1$. Put $T=-(n/j)\log U$. The two densities used before changing $U$ to $T$ are
\[
 \frac{k^n}{(n-1)!}x^{n-1}e^{-kx},\qquad
 \frac{u^{n-1}(1-u)^n}{\mathrm B(n,n+1)} .
\]
Substitute $u=e^{-jt/n}$ and use $1/\mathrm B(n,n+1)=n\binom{2n}{n}$. This yields
\begin{equation}\label{recovery}
 \frac j2\binom{2n}{n}S_n(j,k)=\mathbb E\,G(X,T).
\end{equation}
No positivity assumption on $G$ was used in this identity.

Suppose $G(x_0,t_0)<0$. By continuity and symmetry take $x_0,t_0>0$. Choose $j_n,k_n$ by rounding $n\log(2)/t_0$ and $n/x_0$ to the nearest positive integers. Both belong to $[1,n^2]$ for all sufficiently large $n$. Use these indices in \eqref{recovery}. Since $\mathbb E X=n/k_n$ and $\operatorname{Var}X=n/k_n^2$, we have $X\to x_0$ in probability. Also $U\to1/2$ in probability by the beta mean and variance, hence $T\to t_0$.

For $n\ge2$, $-\log U\ge1-U$ gives
\[
 \mathbb E\,T^{-2}\le
 \left(\frac{j_n}{n}\right)^2
 \frac{\mathrm B(n,n-1)}{\mathrm B(n,n+1)}
 =\left(\frac{j_n}{n}\right)^2 \frac{(2n)(2n-1)}{n(n-1)} .
\]
Consequently \eqref{unif} gives a bounded second moment of $G(X,T)$, which ensures uniform integrability. The right side of \eqref{recovery} converges to $G(x_0,t_0)<0$. Thus a negative sum exists on every sufficiently large grid, which proves both converses.
\end{proof}

The indices can be thinned further. It suffices to take $j,k$ in $\{1^2,2^2,\ldots,n^2\}$, since rounding the square roots of the two targets and squaring still gives $j_n/n\to\log(2)/t_0$ and $k_n/n\to1/x_0$. This version uses $n^2$ sums at each level.

\subsection{The signaling kernel and the propagation function}\label{sec:signal}
Denote by $J(x,t)$ the signaling kernel for $c=1$ and let $w(x,t)=\int_0^t J(x,v)\,\dd v$ for $x,t>0$. In the notation of \cite[Theorem~2.2]{BB}, $w$ is the propagation function. Its transform is $s^{-1}e^{-xh(s)}$. Differentiating on the inversion contour gives $w_t=J$ and $-w_x=2G$.

\begin{corollary}\label{cor:signal}
The three conditions $w\ge0$, $w_t\ge0$ and $-w_x\ge0$ hold simultaneously for all $x,t>0$ if and only if $h$ is a Bernstein function. Equivalently,
\begin{equation}\label{eq:signal}
 \sum_{\ell=0}^n(-1)^\ell\binom n\ell
 \left(\frac{k}{k+h(j+j\ell/n)}\right)^n>0
 \qquad(n,j,k\in\NN).
\end{equation}
The restriction to dyadic levels and the grid of Theorem~\ref{simple} applies here as well.
\end{corollary}
\begin{proof}
Nonnegativity of $w_t$ for every $x>0$ is equivalent to the Bernstein property by \eqref{eq:two}. This property gives the other two inequalities by integration and positivity of $G$. For the sum, the contour of radius $1/t$ gives
\[
 |J(x,t)|\le C t^{-1}\exp(-c_0 x t^{-p}).
\]
After averaging over the gamma variable $X$ above, the right side is $O_{n,k}(t^{pn-1})$ near zero. Fubini therefore applies as in the proof of Theorem~\ref{simple}. The left side of \eqref{eq:signal} multiplied by $j\binom{2n}{n}$ is $\EE J(X,T)$. The bound $|J(X,T)|\le C/T$ gives the same uniform integrability along the concentrating sequences. This proves the claim.
\end{proof}
By Theorem~\ref{reg}, the three signs in Corollary~\ref{cor:signal} persist together up to $B(r)$ on every ray with $0<r<1/2$. For $B(r)<\alpha\le A(r)$ one still has $-w_x\ge0$ and $w\ge0$, since $w(x,t)=2\int_x^\infty G(v,t)\,\dd v$ by \eqref{trans}. The time derivative $w_t$ changes sign for some $x>0$.

\subsection{Normalization of space and time}\label{sec:norm}
Write $\Gamma_1$ for the inversion contour of radius one. Set $d=\alpha-\beta$, $p=\alpha/2$ and $b=\beta/2$ as above.
For $u\in[0,1]$ set
\[
 H_u(z)=\sqrt{u z^\alpha+(1-u)z^\beta},\qquad
 K(u,X)=\frac1{2\pi\ii}\int_{\Gamma_1}
 e^{z-XH_u(z)}\,\frac{H_u(z)}{z}\,\dd z\qquad(X\ge0).
\]
The sector estimates above apply uniformly in $u$. For $c=1$, substitution in the inverse transform gives
\begin{equation}\label{norm}
 2G(x,t)=h(1/t)K\left(\frac1{1+t^d},\, |x|h(1/t)\right).
\end{equation}
Dominated convergence gives continuity up to $u=0,1$.

Moreover $|K(u,X)|\le C e^{-c_1X}$ uniformly in $u$, by the sector bound on $H_u$. Thus $\int_\RR |G(x,t)|\,\dd x$ is bounded for $t>0$, and the normalized formula gives tightness at zero.

\begin{lemma}\label{end}
$K(0,X),K(1,X)>0$ for $X\ge0$. Also $K(u,0)>0$ for every $u\in[0,1]$, irrespective of positivity of the pair.
\end{lemma}
\begin{proof}
For either pure power $H(z)=z^\rho$, $0<\rho<1$, the inverse of $s^{\rho-1}e^{-Xs^\rho}$ is the convolution of $t^{-\rho}/\Gamma(1-\rho)$ with the probability measure of Laplace transform $e^{-Xs^\rho}$. This measure charges every $[0,\varepsilon]$, since otherwise its transform would decay at least as fast as $e^{-\varepsilon s}$. The convolution has a positive lower bound near each fixed positive time, and its continuous representative is strictly positive.

For $u>0$, write $H_u(s)/s=\sqrt u\,s^{p-1} f(s)$, where $f(s)=(1+k s^{-d})^{1/2}$, $k=(1-u)/u$. With $q=d/2\in(0,1)$,
\[
 -(\log f)'(s)=q\left(\frac1s-\frac{s^{d-1}}{s^d+k}\right)
 =q\int_0^\infty s^{q-1}e^{-v s^q}(1-\cos(\sqrt k\,v))\,\dd v.
\]
This is completely monotone. Differentiating $-f'=f[-(\log f)']$ inductively proves that $f$ is completely monotone. Its representing measure has an atom of mass one at zero since $f(+\infty)=1$. Convolution at time one gives $K(u,0)\ge\sqrt u/\Gamma(1-p)>0$.
\end{proof}

We will also use the pure power inverse $P_\theta(t,v)$ with time transform $s^{\theta-1}e^{-v s^\theta}$, for $0<\theta<1$. The first part of the proof gives $P_\theta(t,v)>0$. Scaling the contour gives $P_\theta(t,v)\le C t^{-\theta}e^{-c v t^{-\theta}}$. Integrating in $v$ and taking the time transform shows that $P_\theta(t,\cdot)$ has mass one for every $t>0$.

\section{Comparison of orders and the first loss of positivity}\label{sec:order}
If $d\le1$, $h(s)=s^b(1+s^d)^{1/2}$ is a complete Bernstein function. In the upper half-plane its argument lies between $b\arg s$ and $p\arg s$, so the sector characterization in \cite{SSV} applies. For any Bernstein $h$ with $h(0+)=0$, $h(s)/s$ and $e^{-xh(s)}$ are completely monotone, proving positivity. This includes $r\ge1/2$ in the admissible domain.

Replacing both orders by $\theta$ times their values, $0<\theta<1$, replaces $h(s)$ by $h(s^\theta)$ and $\widetilde G(x,s)$ by $s^{\theta-1}\widetilde G(x,s^\theta)$. Thus both positivity and the Bernstein property descend along a ray by composition. Both properties are relatively closed, since the inequalities for every derivative of the relevant Laplace transforms are preserved under limits at positive $s$.

More precisely, let $g_a(x,t)=G_{a,ra,1}(x,t)$, where the first two subscripts specify the orders. For $1<\theta a<a$ we have
\begin{equation}\label{eq:stableavg}
 g_{\theta a}(x,t)=\int_0^\infty P_\theta(t,v)g_a(x,v)\,\dd v.
\end{equation}
Indeed the transforms agree. The estimate for $P_\theta$ and \eqref{unif} justify Fubini and continuity for positive time. If $g_a\ge0$, the integral is strictly positive since $g_a(x,\cdot)$ cannot be identically zero by \eqref{trans}. Similarly \eqref{vertical} becomes strict after decreasing both orders by the same factor. In fact $\Rr(s+\ii\tau)^\theta>s^\theta$ for $\tau>0$ by differentiation, and $h$ is increasing on the positive axis. Applying \eqref{vertical} at $(s+\ii\tau)^\theta$ proves the assertion.

For a positive pair, the log-convexity and the complex modulus bound of the Laplace transform in \eqref{trans} give
\begin{equation}\label{nec}
 h''(s)\le0,\qquad \Rr h(s+\ii y)\ge h(s)\quad(s>0,\ y\in\RR).
\end{equation}
For the first inequality divide $(\log\widetilde G)''\ge0$ by $x$ and let $x\to\infty$. For the second, take logarithms of $|\widetilde G(x,s+\ii y)|\le\widetilde G(x,s)$ and use the same limit. Set $R=(\alpha-1)^2+(1-\beta)^2$ and $m=2s h'(s)/h(s)=\beta+d s^d/(1+s^d)$. Then $s m'=(m-\beta)(\alpha-m)$ and
\begin{equation}\label{curv}
 4s^2 h''(s)/h(s)=R-1-(m-\alpha-\beta+1)^2 .
\end{equation}

For $\beta<1$ the square vanishes at a unique $s_0>0$. If $R>1$ this contradicts \eqref{nec}. At $R=1$, $h''(s_0)=h'''(s_0)=0$ and $h^{(4)}(s_0)=-h(s_0)m'(s_0)^2/(2s_0^2)<0$. Taylor expansion at $s_0+\ii y$ contradicts the second inequality in \eqref{nec} for small nonzero $y$. Thus $R<1$, also automatic for $\beta=1$. The upper intersection with $R=1$ gives $U(r)$. Relative closedness gives attainment of both thresholds strictly below $U(r)$.

\subsection{A comparison across rays}\label{sec:compare}
Write $\alpha=a$, $\beta=ra$. We show that decreasing $a$ sufficiently quickly as $r$ changes preserves both positivity and the Bernstein property. The comparison is independent of the location and multiplicity of critical zeros.

For a differentiable path of orders, a direct differentiation gives
\[
 \partial_u h_u(s)=F_u(s)\partial_s h_u(s),\quad
 F_u(s)=s\log s\left(\frac{\dot a}a+\frac{\dot r}{s^d+r}\right).
\]
Here $h_u$ denotes the symbol at path time $u$. Keep the orders in a compact subset of the domain with $r>0$, $0<d<2$.
For $T(s)=s\log s/(s^d+r)$ the inverse Laplace transform of $T''$ is a function uniformly bounded by some $M$ there. Indeed in a common closed sector of angle $\phi>\pi/2$ with $d\phi<\pi$, one has $|T''(z)|\le C/|z|$. Near zero subtract $z\log z/r$ before differentiating twice, leaving $O(|z|^{d-1}(1+|\log z|))$. At infinity use $O(|z|^{-1-d}(1+|\log z|))$. Inverting on the contour of radius $1/t$ proves the bound, and fixed-radius inversion verifies the transform. Thus
\[
 -\dot a/a\ge M|\dot r|\quad\Longrightarrow\quad -F_u''\text{ is completely monotone}.
\]

\step{Integration of the differential comparison}
Solve $Y'(v)=F_{1-v}(Y(v))$, $Y(0)=s>0$, on $0\le v\le1$. The logarithm of $Y$ satisfies a linear growth bound, so the solution exists, stays positive and tends to zero as $s\downarrow0$. We claim that $\varphi(s)=Y(1)$ is Bernstein under the displayed condition. Indeed $\partial_sY$ solves a homogeneous scalar linear equation with initial value one. For $n\ge2$ the equation for $\partial_s^nY$ has the same linear part and zero initial value. Its forcing is a sum with positive coefficients of terms
\[
 F_{1-v}^{(k)}(Y)\prod_{i=1}^k\partial_s^{j_i}Y,
 \qquad k\ge2,\quad j_i\ge1,\quad \sum j_i=n.
\]
Each has sign $(-1)^{k-1}(-1)^{n-k}=(-1)^{n-1}$ in the weak sense by induction. Variation of constants proves the claim. Differentiation shows $h_{1-v}(Y(v))$ is constant. Consequently
\[
 h_1=h_0\circ\varphi,\qquad
 \widetilde G_{\rm end}(x,s)=\frac{\varphi(s)}s\widetilde G_{\rm start}(x,\varphi(s)).
\]
Both properties descend by Bernstein composition and complete monotonicity.

On any compact interval in $0<r<1/2$ the two thresholds stay in the compact strip $a_0(r)\le a\le U(r)$. Enlarge it slightly within the admissible domain. Join two nearby ratios by a straight line with $a(u)=a(0)e^{-M|r_1-r_0|u}$. Starting from either attained threshold and reversing the roles of the ratios proves
\[
 |\log A(r_1)-\log A(r_0)|\le M|r_1-r_0|,\qquad
 |\log B(r_1)-\log B(r_0)|\le M|r_1-r_0|.
\]

\step{A strict lower bound for the signaling threshold}
Define $J(u)=(2\pi\ii)^{-1}\int_{\Gamma_1} e^z H_u'(z)\,\dd z$. The time inverse of $h'$ is $h(1/t) J(1/(1+t^d))$ by scaling. The integral gives a continuous function of $u\in[0,1]$ and the orders. At $d=1$, $h$ is complete Bernstein and has a nonzero completely monotone L\'evy density \cite{SSV}. This density is positive everywhere, hence the inverse of $h'$ is strictly positive. The two pure powers also give $J>0$ at the endpoints. Compactness now gives $a_0(r)<B(r)$. The strict upper bound for $B(r)$ requires a uniform estimate for $G$.

\subsection{Localization of the nonpositive set}\label{sec:cone}

\begin{lemma}\label{lem:cone}
For each admissible pair there are $c_1,c_2,t_0>0$ such that
\[
 x,t>0,\quad G(x,t)\le0
 \quad\Longrightarrow\quad t\ge t_0,\qquad c_1\le x/t\le c_2.
\]
The constants can be chosen locally uniformly in the orders. If \eqref{vertical} is strict for all positive $s,\tau$, it remains strict in a neighborhood of the pair. Throughout a possibly smaller neighborhood all nonpositive points in the open quadrant lie in a common compact rectangle there.
\end{lemma}
\begin{proof}
On the vertical line through $s>0$ use the scaling
\[
 h(sz)=h(s)H_u(z),\qquad
 u=\frac{s^d}{1+s^d},\quad m_u=H_u'(1),\quad k_u=-H_u''(1).
\]
For $t/x=h'(s)$ and $x>0$, put $\Lambda=xh(s)$, so $st=\Lambda m_u$. The inverse transform becomes
\begin{align}
 G(x,t)&=\frac{h(s)e^{st-\Lambda}}{4\pi}\int_\RR C_u(y)e^{-\Lambda\psi_u(y)}\,\dd y,\label{saddle}\\
 C_u(y)&=\frac{H_u(1+\ii y)}{1+\ii y},\qquad
 \psi_u(y)=H_u(1+\ii y)-1-\ii m_u y.\notag
\end{align}
On any compact set of $u$ with $k_u>0$ and $\Rr\psi_u(y)>0$ for $y\ne0$, the integral is uniformly
\[
 \sqrt{2\pi/(\Lambda k_u)}\,(1+o(1))\qquad(\Lambda\to\infty).
\]
Indeed near zero $\psi_u(y)=k_u y^2/2+O(|y|^3)$, and away from zero there is a uniform positive gap on bounded intervals. At infinity $\Rr H_u(1+\ii y)\ge c |y|^b$ uniformly by the sector estimate. Rescale by $\sqrt\Lambda$ and apply dominated convergence. These conditions hold in neighborhoods of $u=0,1$ because $\Rr(1+\ii y)^\rho>1$ for $y\ne0$, $0<\rho<1$.

For any positive $t/x$ there is at least one solution of $h'(s)=t/x$, by the limits at zero and infinity. When the ratio tends to zero or infinity the corresponding $s$ tends to infinity or zero. If $X=xh(1/t)\to\infty$ then $\Lambda\to\infty$. Indeed
\[
 X=\Lambda H_u(1/(st))\le \Lambda\max\{(\Lambda m_u)^{-p},(\Lambda m_u)^{-b}\},\qquad b\le m_u\le p .
\]
Thus \eqref{saddle} gives positivity for sequences escaping every cone with $X\to\infty$. If instead $X$ is bounded, a subsequence has a limit in the normalized variables of \eqref{norm}. For escaping ratios, either time approaches an endpoint or $X\to0$ along a further subsequence. Lemma~\ref{end} gives strict positivity again. Within a fixed cone $X\to0$ as $t\downarrow0$, proving the lower time cutoff.

If \eqref{vertical} holds, it implies $h''\le0$ directly by Taylor expansion. Hence $R<1$ by \eqref{curv} and its fourth-order argument, and $k_u>0$ everywhere including the pure powers. If \eqref{vertical} is strict, the uniform asymptotic holds on $[0,1]$. Then all nonpositive points lie in a compact rectangle in the open quadrant, by the cone bounds. The estimates are uniform in a neighborhood of these orders by compactness.

Indeed, at large $t$ inside the cone, $X=xh(1/t)\ge c_1t^{1-b}$ tends to infinity locally uniformly. This is where the estimate for the full interval $0\le u\le1$ is needed. At small frequencies the local uniformity follows by dividing the real part of $\psi_u$ by $y^2$ and using its positive continuous extension. At large frequencies one uses the sector estimate with the minimum of $b$ over a compact neighborhood.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{reg}]
For Bernstein $h$ its L\'evy measure $\nu$ has infinite mass near zero since $h$ is unbounded and $h(s)/s\to0$ at infinity. Thus
\[
 \Rr h(s+\ii y)-h(s)=\int_0^\infty e^{-st}(1-\cos yt)\,\nu(\dd t)>0\qquad(y\ne0).
\]
The measure has unbounded support since $h'(0+)=\infty$. The inverse of $h(s)/s$ is the strictly positive tail $\nu((t,\infty))$. The probability measure of transform $e^{-xh(s)}$ charges each neighborhood of zero by sublinearity. Convolution gives $G>0$. The compact rectangle argument and continuity therefore give interiority in $\Pos$ at $B(r)$. This proves $B(r)<A(r)$.

Together with \eqref{eq:stableavg}, the comparison across rays and the strict bound from \eqref{curv}, this proves the theorem.
\end{proof}

\subsection{Finite contacts and the direction of crossing}\label{sec:finite}

At each threshold $A(r)$ at least one of the two contacts defined in the introduction occurs. Otherwise Lemma~\ref{lem:cone} confines the possible zeros for nearby orders to one compact rectangle. The positive minimum there would persist upon increasing the order. Conversely, \eqref{eq:stableavg} and the strict version of \eqref{vertical} exclude both contacts below $A(r)$. In particular $A(r)$ is the least $a\in(a_0(r),U(r))$ for which one of the systems
\[
 \Rr h(s+\ii\tau)=h(s)\quad(s,\tau>0)
 \quad\text{or}\quad
 G(x,t)=G_x(x,t)=G_t(x,t)=0\quad(x,t>0)
\]
has a solution, with the symbols evaluated at $(a,ra)$. The derivative conditions follow from nonnegativity at the threshold whenever the second alternative occurs there.

Fix $r$ and write $g_a(x,t)=G_{a,ra,1}(x,t)$. The derivative below is taken at fixed $x,t$ while both orders vary along the ray. Its sign is strict even at a degenerate minimum in space and time.

\begin{proposition}\label{cross}
At every finite zero $(x_0,t_0)$ of $g_a$ for $a=A(r)$, one has
\begin{equation}\label{hopf}
 \left.a\,\partial_a g_a(x_0,t_0)\right|_{a=A(r)}
 =-t_0\int_0^{t_0}\frac{g_{A(r)}(x_0,v)}{(t_0-v)^2}\,\dd v<0.
\end{equation}
In particular, at that same point the kernel is negative for every sufficiently small increase in the order along the ray.
\end{proposition}
\begin{proof}
By Lemma~\ref{end} and symmetry take $x_0>0$. Set $f(t)=g_a(x_0,t)$, $F(s)=\widetilde g_a(x_0,s)$ at $a=A(r)$. The function $f$ is real analytic on $(0,\infty)$ and flat at zero. Indeed the contour in Section~\ref{sec:kernel} permits a small complex sector about each $t>0$. For $t\downarrow0$ take $\rho=1/t$ there. The factor $e^{-x_0 h(z)}$ gives a bound by a polynomial in $1/t$ times $e^{-c t^{-p}}$ even after any fixed number of time derivatives. These bounds are locally uniform for positive $x_0$ and nearby orders, also after order differentiation, since the extra logarithms are absorbed by exponential decay.

Differentiate $\widetilde g_{\theta a}(x_0,s)=s^{\theta-1}F(s^\theta)$ at $\theta=1$. The transform of $a\,\partial_a g_a(x_0,\cdot)$ is
\[
 (\log s)(F(s)+sF'(s))=(\log s)\,\mathcal L q(s),
 \qquad q(t)=-t f'(t).
\]
Extend $q$ by zero to negative times. Frullani's integral for $\log s$ gives the continuous inverse
\[
 \int_0^\infty\frac{e^{-w}q(t)-q(t-w)}{w}\,\dd w .
\]
Indeed the numerator is $O(w)$ at zero by local differentiability. For transform interchange, $q,q'$ have exponential bounds by the fixed-radius contour and flatness at zero, so the same estimate holds with an exponential weight in $t$. At large $w$ the translated term vanishes for $w>t$ and the remaining term decays exponentially.

At $t=t_0$, $f(t_0)=f'(t_0)=0$ and the inverse equals $\int_0^{t_0} v f'(v)/(t_0-v)\,\dd v$. Integration by parts proves \eqref{hopf}, with vanishing upper endpoint term since $f(v)=O((t_0-v)^2)$. Finally $f\ge0$ and cannot vanish identically on $(0,t_0)$ by analyticity and \eqref{trans}.
\end{proof}

\begin{corollary}\label{regular}
Suppose \eqref{vertical} is strict at the pair $(A(r_0),r_0 A(r_0))$ for some $0<r_0<1/2$. Then $A$ is locally semiconcave near $r_0$. More precisely, $A(r)-Cr^2/2$ is concave on a neighborhood of $r_0$ for some $C<\infty$.
\end{corollary}
\begin{proof}
Let $a_*=A(r_0)$ and write $g(a,r,x,t)=G_{a,ra,1}(x,t)$. By Theorem~\ref{reg} and Lemma~\ref{lem:cone}, for every nearby $r$ the critical pair has a zero in a common compact rectangle in the open quadrant, and all its zeros there lie in this rectangle.

Let $Z$ be the nonempty compact zero set at $(a_*,r_0)$ in this rectangle. At every point of $Z$, Proposition~\ref{cross} gives $g_a<0$, where the subscript now denotes a partial derivative. The implicit function theorem represents the local solutions of $g=0$ as
\[
 a=\phi_j(r,x,t)
\]
on finitely many patches whose interiors cover $Z$. Use a common interval for $r$ about $r_0$ and compact boxes $E_j$ in $(x,t)$ inside the patches. The functions $\phi_j$ are twice continuously differentiable on neighborhoods of these products by the contour formula. Choose the boxes with interiors still covering $Z$. After shrinking the interval, every threshold zero is on one of the graphs. Otherwise a sequence of omitted zeros has a subsequence converging to a point of $Z$, contradicting the local representation.

Every graph value lies at or above $A(r)$ since all smaller admissible orders give strict positivity. At least one graph attains $A(r)$. Thus
\[
 A(r)=\min_j\min_{(x,t)\in E_j}\phi_j(r,x,t).
\]
The partial derivatives in $r$ are uniformly bounded on these products, proving the Lipschitz bound. Take $C$ to be a common upper bound on the second partial derivatives in $r$. Each $\phi_j(r,x,t)-Cr^2/2$ is concave in $r$. The pointwise infimum of concave functions is concave, giving the assertion.
\end{proof}

The minimum representation allows several simultaneous contacts and a singular Hessian in space and time. Different contacts may contribute different derivatives with respect to $r$.

\section{Sign changes in space and time}\label{sec:osc}
Let $N_t(x)$ count the changes of sign of $t\mapsto G_c(x,t)$ for $t>0$ at fixed $x>0$, and $N_x(t)$ those of $x\mapsto G_c(x,t)$ for $x>0$ at fixed $t>0$. A zero of even multiplicity contributes nothing. Write $f_-=\max\{-f,0\}$. The vertical inequality determines the growth of both counts.
\begin{theorem}\label{osc}
Both counts are finite and even. Outside $\Pos$, both are at least two on some open intervals of their respective arguments. All nonpositive points in the positive quadrant satisfy $t\ge t_0>0$ and $0<c_1\le x/t\le c_2<\infty$. For some $C,\gamma>0$,
\[
 \int_\RR (G_c(x,t))_-\,\dd x\le C e^{-\gamma t}.
\]
More precisely, the counts have the following behavior.
\begin{enumerate}
\item If \eqref{vertical} is strict everywhere, the nonpositive set is compact in the open quadrant. Both counts vanish eventually.
\item If \eqref{vertical} holds with equality somewhere, nonpositive points at infinity can approach only finitely many ratios $x/t$. Then $N_t(x)=o(x)$ and $N_x(t)=o(t)$.
\item If \eqref{vertical} fails, $N_t(x)\asymp x$ and $N_x(t)\asymp t$ as the respective arguments tend to infinity.
\end{enumerate}
\end{theorem}

\begin{proof}
By the scaling in Section~\ref{sec:kernel} it suffices to prove Theorem~\ref{osc} at $c=1$. Positive dilations preserve the stated orders of growth and rescale the exceptional ratios by a common factor.
By Lemma~\ref{lem:cone} it suffices to estimate the negative part for $x\ge c_1t$. Choose $R>0$ small in \eqref{dec}, so $\gamma_R c_1>2R$ since $b<1$. Integration over this half-line and symmetry give the claimed exponential bound, using the time cutoff. Analyticity of the two slices and positivity at their ends imply finite even numbers of sign changes. A negative point persists on an open rectangle, giving at least two changes on every slice through it.
 The strict case now follows from Lemma~\ref{lem:cone}.

\step{A common upper bound} In the cone write the two slice functions as
\[
 F_L(v)=G(L,Lv)\qquad\text{or}\qquad F_L(v)=G(Lv,L)
\]
with $v$ in a compact positive interval. Both extend holomorphically to a fixed connected neighborhood of that interval and satisfy $|F_L|\le e^{CL}$ for $L\ge1$ there. For the first use the sector contour with fixed radius and $v$ in a narrow sector about the positive axis. For the second, the linear decay on the rays dominates $O(L|z|^p)$ uniformly for bounded $v$.

Choose a fixed ratio beyond the cone such that $t/x=h'(s)$ for $s$ close enough to zero or large enough to use the strict estimates in \eqref{saddle}. Enlarge the interval to include that ratio in the appropriate coordinate, calling it $v_0$. There $|F_L(v_0)|\ge e^{-C'L}$ for large $L$. Map a simply connected neighborhood of the enlarged interval conformally to a disk with $v_0$ going to zero. The interval maps into a smaller concentric disk. Jensen's formula on an intermediate circle then gives $O(L)$ zeros, counted with multiplicities.

\step{The equality case}
Suppose \eqref{vertical} holds. There can be only finitely many pairs $(s,\tau)$ with $s,\tau>0$ and $\Rr h(s+\ii\tau)=h(s)$. To see this, put $z=1+\ii y$, $y=\tau/s$, and $R_j+\ii I_j=z^j$ for $j=\alpha,\beta$. The condition $\Rr H_u(z)\ge1$ is equivalent to
\[
 P(u,y):=uR_\alpha+(1-u)R_\beta-1+
 \tfrac14(uI_\alpha+(1-u)I_\beta)^2\ge0.
\]
The values at the endpoints $u=0,1$ of this quadratic are strictly positive by the pure powers. An interior zero must be a double root and determines a unique $u$. Its discriminant is real analytic in $y$. It is not identically zero. Indeed as $y\downarrow0$ the coefficients of $P(u,y)/y^2$ tend to those of $k_u$, which by \eqref{curv} is a positive quadratic with strictly negative discriminant since $R<1$ and $d>0$. Here one uses
\[
 k_u=\tfrac14\big(1-R+(\beta+du-\alpha-\beta+1)^2\big).
\]
Small and large $y$ are excluded uniformly by Section~\ref{sec:cone}. This proves finiteness because $u=s^d/(1+s^d)$ is strictly increasing.

Only the ratios $t/x=h'(s)$ from this finite list can be limits at infinity of nonpositive points. Indeed $h'$ decreases strictly and \eqref{saddle} is uniformly positive for the other ratios on compact subsets away from the list.

\step{A local zero estimate}
Let $v_*$ be one of the exceptional ratios in either slice variable and let $\delta>0$ be small. Put $v_0=v_*+2\delta$, chosen off the exceptional set, and $s_0$ the real saddle at $v_0$. Put $B_0=s_0v_0-h(s_0)$ for the time slice and $B_0=s_0-v_0 h(s_0)$ for the space slice. Formula \eqref{saddle} gives, for sufficiently large $L$ depending on $\delta$,
\[
 |F_L(v_0)|\ge c_\delta L^{-1/2}e^{LB_0}.
\]
We claim that for $|v-v_0|\le5\delta$,
\[
 |F_L(v)|\le C\exp\{L(B_0+C\delta)\},
\]
with $C$ independent of small $\delta$. On a fixed central part of the vertical line through $s_0$ this follows from \eqref{vertical}, since the exponent is linear in $v$ and $s_0$ lies in a compact positive interval.

At heights $\pm T$ bend the vertical line to the left on rays of arguments $\pm\phi$ starting at $s_0\pm\ii T$, with $\pi/2<\phi<\pi/\alpha$. The contour change holds first for real $v$ by the sector bounds, and then gives analytic continuation. On the bent rays at distance $w$ from the bend, $\Rr z=s_0-w|\cos\phi|$, $|z|\asymp T+w$, and $\Rr h(z)\ge c(T+w)^p$. For the center $v_0$, the real phase is therefore at most $B_0+C_1-c_2(w+T^p)$, uniformly. Perturbing $v$ costs at most $C_3\delta(1+T+w)$. Choose $T$ large first and then $\delta$ small. This leaves exponential decay in $L(1+w)$ relative to $e^{LB_0}$, proving the claim.

Jensen's formula on disks centered at $v_0$ of radii $4\delta$ and $5\delta$ bounds the number of zeros in $[v_*-\delta,v_*+\delta]$ by
\[
 C L\delta+O_\delta(1+\log L).
\]
The complementary compact intervals have no zeros for large $L$. Divide by $L$ and let $\delta\downarrow0$ to obtain both sublinear bounds.

\step{Failure of the vertical inequality} Suppose $m(s)=\min_{y\in\RR}\Rr h(s+\ii y)<h(s)$ somewhere. This persists on an interval of $s$ where minimizers lie in a common compact set away from zero, by the growth at infinity. We show there is a smaller closed interval of positive length on which the positive minimizing frequencies form finitely many distinct analytic branches $y_j(s)$ with
\[
 z_j=s+\ii y_j(s),\qquad h'(z_j)\in\RR,\qquad \Rr h''(z_j)<0.
\]

\step{Choosing the interval}
Stationary frequencies solve $\Imr h'(z)=0$. On a slightly larger compact rectangle the zeros of $h''$ are finite. Elsewhere this level set is a smooth real analytic curve by the Cauchy--Riemann equations. Its projection to $s$ has a critical point exactly when $\Rr h''(z)=0$. By Sard's theorem choose an interior value of $s$ avoiding all these critical values and projections of the finitely many zeros of $h''$. Each minimum there is nondegenerate, so there are finitely many, continued by the implicit function theorem. No other minimizing branch can appear arbitrarily close, by compactness. Shrink to an interval where all differences of branch heights either vanish identically or have fixed strict sign. Retain only the lowest branches.

Differentiating the minimum value along any retained branch yields
\begin{equation}\label{der}
 m'(s)=h'(z_j)>0,\qquad
 m''(s)=\frac{|h''(z_j)|^2}{\Rr h''(z_j)}<0.
\end{equation}
In fact $\Rr(h^2)'(z)>0$ on the right half-plane since both powers in the derivative have exponents strictly between $-1$ and 1. Thus a real $h'(z_j)$ is positive. The second identity follows by differentiating $\Imr h'(z_j)=0$. Also $h^2$ is injective on the right half-plane by integrating its derivative along a segment. Hence the positive numbers $\Imr h(z_j)$ are pairwise distinct since the real parts are equal. By compactness these numbers and the $y_j$ are each uniformly separated from zero and from one another within their respective lists.

\step{The phase on a fixed interval of slopes}
Use $v=t/x=m'(s)$ as parameter and $s=s(v)$ by \eqref{der}. Write
\[
 \theta_j(v)=v y_j(s)-\Imr h(z_j),\qquad
 a_j(v)=\frac{h(z_j)}{z_j\sqrt{-h''(z_j)}}
\]
with the square root of positive real part. These amplitudes never vanish.

Inversion on the line through $s$ gives, uniformly on this interval,
\begin{equation}\label{asym}
 G(x,xv)=\frac{e^{x(sv-m(s))}}{\sqrt{2\pi x}}
 \left(\Rr\sum_j a_j(v)e^{\ii x\theta_j(v)}+o(1)\right).
\end{equation}
Indeed the phase on the line is $v(s+\ii y)-h(s+\ii y)$. Its first derivative vanishes at $y_j$ and its second derivative there is $h''(z_j)$ with uniformly negative real part. Choose disjoint neighborhoods and rescale each by $\sqrt x$. The integrands are bounded by a common Gaussian, and Taylor expansion yields the complex Gaussian integral with the stated square root. The conjugate neighborhoods supply the real part and cancel the factor $1/2$ in \eqref{trans}. The remaining compact part has a uniform exponential gap, and at infinity $\Rr h(s+\ii y)\ge c|y|^p$.

For a fixed large time instead set $u=x/t$, $v=1/u$. The phases are then $t\,u\theta_j(1/u)$. Differentiation at the stationary points gives
\[
 \theta'_j(v)=y_j(s),\qquad
 \frac{\dd}{\dd u}\big(u\theta_j(1/u)\big)=-\Imr h(z_j).
\]
Both lists of frequencies therefore have distinct absolute values uniformly separated from each other and from zero.

\step{A sign change on each sufficiently long rescaled interval}
For either slice let $L$ be its large argument and let $v$ now denote its free ratio. Discard the positive prefactor of \eqref{asym}. On a subinterval $v=v_0+z/L$, $0\le z\le M$, the expression in parentheses equals
\[
 P(z)+o(1),\qquad P(z)=\Rr\sum_j b_j e^{\ii\omega_j z}
\]
uniformly for fixed $M$, by Taylor expansion. The moduli of $b_j$ are bounded above and below by positive constants, independently of $L,v_0$. The factors $e^{\ii L\theta_j(v_0)}$, or their spatial counterparts, have been included in $b_j$. Frequency separation gives
\[
 \left|\int_0^M P\right|\le C,\qquad
 \int_0^M P^2=\frac M2\sum_j|b_j|^2+O(1).
\]
Since $|P|\le C'$, the integral of $|P|$ is at least $cM$ for large fixed $M$. Both positive and negative parts thus have means bounded below. Take $L$ sufficiently large to preserve both signs. Packing disjoint such intervals into a fixed interval of ratios gives $\gtrsim L$ changes in either slice. The common upper bound proved above gives the opposite estimate.
\end{proof}

\begin{proposition}\label{prop:power}
For fixed orders satisfying \eqref{vertical} with equality at a positive frequency, there is an even integer $m\ge2$ such that for $L\ge2$,
\[
 N_t(L)+N_x(L)=O\big(L^{1-1/m}(\log L)^{1/m}\big).
\]
If all the discriminant zeros corresponding to equality have order two, the bound improves to $O(\sqrt L)$.
\end{proposition}
\begin{proof}
Near a contact $(u_i,y_i)$, the quadratic $P$ in the proof of Theorem~\ref{osc} has the form
\[
 P(u,y)=a(y)(u-U(y))^2+b(y),\qquad a(y_i)>0,
\]
where $a,U,b$ are analytic, $U(y_i)=u_i$, and $b$ is nonnegative near $y_i$ since the minimum remains interior. The order $m_i$ of its zero equals the order of the discriminant there. It is finite and even. Since $U$ is locally Lipschitz,
\[
 P(u,y)\ge c\left(|u-u_i|^{m_i}+|y-y_i|^{m_i}\right)
\]
on a sufficiently small neighborhood. The same bound holds for $\Rr\psi_u(y)$ because $P=((\Rr H_u)^2-1)(1+(\Imr H_u)^2)$ at $1+\ii y$. Use also the reflected neighborhoods. In the cone $\Lambda\asymp L$, and the map from a slice ratio to $u$ has nonzero derivative by $h''<0$. Thus the contributions of these neighborhoods to the integral in \eqref{saddle} have total absolute value at most
\[
 C L^{-1/m}\exp(-cL\,\mathrm{dist}(v,\mathcal E)^m),
 \qquad m=\max_i m_i,
\]
where $\mathcal E$ is the finite exceptional set in the chosen slice coordinate $v$. The integral near zero has a positive leading term uniformly comparable to $L^{-1/2}$. The rest is exponentially small. Nonpositive points must therefore lie within $\delta=K(\log L/L)^{1/m}$ of $\mathcal E$, for a sufficiently large fixed $K$. For $m=2$ take $\delta=K/\sqrt L$ instead.

The same comparison gives $|F_L(v_*+2\delta)|\ge c L^{-1/2}e^{LB_0}$ with $c$ independent of $L$. The complex upper bound in the proof of Theorem~\ref{osc} is uniform for these shrinking disks. Jensen's estimate $O(L\delta+\log L)$ proves both claims.
\end{proof}

\section{Optimal subordination of cosine families}\label{sec:cos}
The probability representation for $\alpha-\beta\le1$ is part of the multi-term theory of Bazhlekova and Bazhlekov \cite{BB}. Here we characterize its full range for two orders and compute the exact bound also outside that range.

Let $C$ be a strongly continuous cosine family on a Banach space $E$ with generator $L$ and bound $\|C(x)\|\le M e^{\omega |x|}$. Consider the problem
\[
 {}^CD_t^\alpha u+c\,{}^CD_t^\beta u=Lu,\qquad
 u(0)=v,\qquad u'(0)=0 .
\]
The mild solution family $u(t)=S_L(t)v$ is characterized by the Laplace transform
\[
 \widehat S_L(s)=\frac{h_c(s)^2}{s}(h_c(s)^2-L)^{-1}
\]
for sufficiently large real $s$. A universal probability subordination means a family of probability measures on $[0,\infty)$, one for each $t>0$, independent of $E$ and $C$, whose integrals against $C$ equal $S_L(t)$ for every such family. Recall that a strongly continuous cosine family satisfies $C(0)=I$ and $C(u+v)+C(u-v)=2C(u)C(v)$. We use its standard resolvent formula as in \cite{ABHN}.
\begin{theorem}\label{cos}
For any strongly continuous cosine family $C$ with generator $L$ on a Banach space, the solution family with zero initial velocity is
\[
 S_L(t)=2\int_0^\infty G_c(x,t) C(x)\,\dd x .
\]
A universal probability subordination holds precisely for $(\alpha,\beta)\in\Pos$. At each $t>0$ the optimal bound over contractive cosine families on all Banach spaces is
\[
 \sup_C\|S_L(t)\|=\|G_c(\cdot,t)\|_1
 =1+2\int_\RR(G_c(x,t))_-\,\dd x.
\]
One positive cosine family on $C_0(\RR)$ attains equality at all times.
\end{theorem}

\begin{proof}
The strong integral in Theorem~\ref{cos} exists by \eqref{dec} and is strongly continuous for $t>0$. At zero it converges strongly to the identity by mass one, \eqref{norm}, the uniform exponential majorant for $K$ and strong continuity of $C$. It has an exponential bound by the same argument for small time and \eqref{dec} thereafter. Fubini for large $s$ and the cosine resolvent formula give
\[
 2\int_0^\infty \widetilde G_c(x,s)C(x)\,\dd x
 =\frac{h_c(s)}s\int_0^\infty e^{-h_c(s)x}C(x)\,\dd x
 =\widehat S_L(s).
\]
For $v\in D(L)$, closedness of $L$ and commutation with $C$ on the domain give $S_L(t)v\in D(L)$ and $LS_L(t)v=S_L(t)Lv$. Equivalently the Volterra equation on the domain is $S_L(t)v=v+(k*S_L(\cdot)Lv)(t)$ with $\widehat k=1/h_c^2$. The inverse $k$ is locally integrable by sector inversion, with $k(t)=O(t^{\alpha-1})$ at zero.

\step{One family detects every failure}
Take $E=C_0(\RR)$ and
\[
 (C(x)f)(z)=\tfrac12(f(z+x)+f(z-x)).
\]
This positive contractive cosine family gives convolution with $G_c(\cdot,t)$. Evaluation at zero and the Riesz representation theorem give norm at least $\|G_c(\cdot,t)\|_1$. The opposite inequality holds for every contractive family by the integral formula. If $G_c$ is negative anywhere, a nonnegative test function supported in a negative interval gives a negative output. Conversely, a nonnegative kernel yields the probability measure $2G_c(x,t)\,\dd x$ on the positive half-line. It is the unique universal measure on $[0,\infty)$, even among finite signed measures, since testing at zero on all even $f\in C_0(\RR)$ recovers its action on $C_0([0,\infty))$.
\end{proof}
By Theorem~\ref{osc} the optimal norm excess decays exponentially at large times even when both sign counts grow linearly. In Corollary~\ref{rate} we determine how its maximum over time first becomes positive near the wave endpoint.

\subsection{Dependence of the maximal norm on the orders}\label{sec:normloss}
For the maximal excess over the contractive bound put
\[
 \mathcal D(a,r)=\sup_{t>0}\big(\|G_{a,ra,1}(\cdot,t)\|_1-1\big)
\]
for $0<r<1/2$ and $1<a<2$. The same value applies to every $c>0$ by time scaling.
\begin{proposition}
The function $\mathcal D$ is continuous in the orders. For fixed $r$ it vanishes for $a\le A(r)$ and is strictly increasing for $a>A(r)$. Whenever it is positive, the supremum is attained at a finite positive time.
\end{proposition}
\begin{proof}
By \eqref{norm} the supremum equals the maximum of $\int_0^\infty|K(u,X)|\,\dd X-1$ on $0\le u\le1$. This expression depends continuously on $u$ and on the orders by the uniform exponential estimate. Both endpoint values vanish by positivity and mass. This proves continuity and attainment.

For $1<a_1=\theta a_2<a_2$ apply \eqref{eq:stableavg} in $L^1(\RR)$, which is justified by the uniform norm bound. If $\mathcal D(a_1,r)>0$, take its maximizing time. The triangle inequality bounds $\mathcal D(a_1,r)$ by the average of the norm excess at $a_2$. This is strictly less than $\mathcal D(a_2,r)$ since $P_\theta(t,v)>0$ for $v>0$ and by Lemma~\ref{lem:cone} the excess at $a_2$ vanishes on a positive time interval near zero.
\end{proof}

\section{A finite contact near the wave equation}\label{sec:wave}

We prove Theorem~\ref{main} by locating the first zero in space and time. Write $\eta=\alpha-\beta-1$ and $\eps=2-\alpha$. We will show that in a neighborhood of $(2,1)$ on the side $\eta>0$ there is a function $\mu$, smooth up to zero, such that
\begin{equation}\label{eq:wavealt}
 (\alpha,\beta)\in\Pos\quad\Longleftrightarrow\quad
 \eps\ge\eta^2-\sqrt2\,\eta^{5/2}+\eta^3\mu(\sqrt\eta),
 \qquad \mu(0)=\mi .
\end{equation}
The coefficient of $\eta^{5/2}$ arises by minimizing a quadratic in a rescaled space variable. The next coefficient requires a second minimization in the time variable. For this reason the expansion has to be uniform in both variables.

\subsection{The rescaled inverse and its first terms}\label{sec:window}
Take $c=1$ and work uniformly for $\mu$ in a compact interval about $\mi$. Put
\[
 \eta=q^2,\quad d=1+q^2,\quad
 \lambda=1-\sqrt2 q+\mu q^2,\quad
 \eps=\lambda q^4,\quad p=1-\eps/2,\quad b=p-d/2.
\]
Thus $\alpha=2p$, $\beta=2b$. Substituting $s=\eta^{-1/d}z$ gives
\[
 H(z)=\eta^{p/d}h(s)=z^p(1+\eta z^{-d})^{1/2},\qquad
 X=q^4 |x|\eta^{-p/d}.
\]
Up to positive scaling, we invert
\begin{equation}\label{test}
 A(z)e^{-XH(z)/q^4},\qquad
 A(z)=H(z)/z\quad\text{or}\quad A(z)=B(z)=(1+\eta z^{-d})^{1/2}.
\end{equation}
The original amplitude is $H/z=z^{p-1}B$. The new time equals the original time multiplied by $\eta^{-1/d}$.
Fix $0<W<\infty$, $0<X=qw\le qW$, and $3/2\le y\le5/2$. Let $J_A(X,y)$ be the inverse of \eqref{test} at time $X/q^4+y$ multiplied by $e^{X/(2q^2)}$. Define
\[
 \I_y(F)=\frac{1}{2\pi\ii}\int_\Gamma e^{yz}F(z)\,\dd z,\qquad
 P_q(z)=\frac{z+q^2/2-H(z)}{q^4}.
\]
The contour runs inward on the lower ray of angle $-2\pi/3$ to radius one, along the arc through 1, and outward on the upper ray. Then
\[
 J_A(X,y)=\I_y(Ae^{XP_q}).
\]
For each fixed small $q>0$ and $X>0$, inversion is absolutely convergent on a right vertical line. The deformation is valid since $d(2\pi/3)<\pi$. At infinity $H\sim z^p$ has positive real part bounded below by $c_q |z|^p$ in a small angular neighborhood of the imaginary axis. Further left, linear decay from the time factor dominates $O_q(|z|^p)$.

Write $L=\log z$ and set
\begin{align*}
 P_\lambda^0&=\tfrac12(\lambda z+1)L+1/(8z),\qquad P=P_1^0,\\
 Q&=L/4-L^2/4-L/(4z)-1/(16z^2).
\end{align*}
For either amplitude in \eqref{test}, uniformly in the indicated ranges,
\begin{align}
 J_A(X,y)={}&q^2/2+X\I_y(P_\lambda^0)
 +\tfrac12 X^2\I_y((P_\lambda^0)^2)\notag\\
 &+q^2X\I_y\big(Q+P/(2z)\big)+\tfrac16X^3\I_y(P^3)+O(q^4).
 \label{expansion}
\end{align}

\step{Uniform remainder}
On $\Gamma$, writing $r=|z|$, binomial expansion and Taylor expansion of $e^{-aL}$ for $a\ge0$ give
\[
 P_q=P_\lambda^0+q^2Q+O\big(q^3r(1+\log r)^3\big),\qquad
 A=1+q^2/(2z)+O\big(q^4(1+\log r)^2\big).
\]
Indeed expand $(1+q^2 z^{-d})^{1/2}$ through the cubic term. In $Q$, replacing $\lambda$ by 1 costs $O(q)$ times the indicated weight. The bounds follow from $|e^{-aL}|\le1$ and Taylor's integral remainder. Also $|P_q|\le Cr(1+\log r)$ and $\Rr P_q\le C(1+\log r)$ on the rays. For the latter use $\Rr(z-z^p)\le0$ and $|1-z^{p-d}|\le Cq^2 |L|$. The arc is compact. Thus the exponential Taylor remainder through degree three is integrable with integral $O(X^4)$ after including $e^{yz}$. This proves \eqref{expansion} since $\I_y(1)=0$.

\subsection{The transition coefficient}\label{sec:coeff}
Put $H_0=\gamma_{\rm E}+\log2$, where $\gamma_{\rm E}$ is Euler's constant. Hankel's formula \cite{DLMF} gives all the coefficients in \eqref{expansion} by differentiation, since
\[
 \I_y(z^k L^j)=
 \left.\partial_v^j\frac{y^{-1-v}}{\Gamma(-v)}\right|_{v=k}.
\]
In particular
\[
 \I_y(P_\lambda^0)=\frac{(y-2)^2}{8y^2}+\frac{\lambda-1}{2y^2}.
\]
The remaining values at $y=2$ are
\begin{align*}
 \I_2(P^2)&=1/32,&
 \I_2(zLP)&=-3/16,\\
 \I_2(zP^2)&=5/64-H_0/16,&
 \I_2(Q+P/(2z))&=-(1+H_0)/4.
\end{align*}
\[\I_2(P^3)=
 25/256-21 H_0/128+3H_0^2/64-\pi^2/128.\]
These identities can be checked by multiplying out the powers of $P$. At $v=k+u$ use $2^{-u}/\Gamma(1-u)=1-H_0u+(H_0^2/2-\pi^2/12)u^2+O(u^3)$. For $k\ge0$ multiply by $2^{-1-k}\prod_{j=0}^k(-u-j)$. For $k<0$ multiply by $2^{-1-k}/\prod_{j=1}^{-k-1}(j-u)$. The cubic logarithms occur only with $k\ge0$.

\step{The critical point}
Set $w_*=4\sqrt2$ and $v_*=-2\sqrt2(9/4-H_0)$. For bounded $v$ and $w\to w_*$, substitution of $y=2+qv$ in \eqref{expansion} yields
\begin{equation}\label{square}
 J_A(qw,2+qv)=q^2\frac{(w-w_*)^2}{64}
 +\sqrt2\,q^3\left(\frac{(v-v_*)^2}{8}+\frac{\mu-\mi}{2}+o(1)\right).
\end{equation}
Indeed the coefficient of $q^2$ is $1/2-\sqrt2 w/8+w^2/64$. At $w=w_*$ the coefficient of $q^3$, divided by $\sqrt2$, is
\[
 \frac{v^2}{8}+\frac{9/4-H_0}{\sqrt2}v
 +\frac\mu2+H_0^2-\frac92 H_0+\frac{49}{12}-\frac{\pi^2}{6}.
\]
Completing the square cancels $H_0$ and gives \eqref{square}. For $\mu<\mi$ take $w=w_*$, $v=v_*$, $A=H/z$. The inverse is negative. This proves exclusion for each fixed $\mu<\mi$ and sufficiently small $q$.

To obtain sufficiency, we first locate all possible nonpositive points in this time interval. We then prove that the remaining times and all larger spatial scales give strictly positive values for the original amplitude.
\begin{lemma}\label{window}
Fix $W>w_*$. If $0<X\le Wq$, $3/2\le y\le5/2$ and $J_A(X,y)\le0$ for either amplitude, then
\[
 w=X/q=w_*+O(\sqrt q),\qquad y=2+qv,\qquad |v|\le C.
\]
Furthermore if $q\to0$ and $\mu\to\mi$ along such a sequence then $v\to v_*$.
\end{lemma}
\begin{proof}
For a sequence of such points use \eqref{expansion} to obtain
\[
 J_A=qw\frac{(y-2)^2}{8y^2}
 +q^2\left(\frac12-\frac{\sqrt2 w}{2y^2}+\frac{w^2}{2}\I_y(P^2)\right)+O(q^3).
\]
Thus $w$ stays away from zero, and $y\to2$. The bracket is $(w-w_*)^2/64+O(|y-2|)$. It follows that
\[
 c q(y-2)^2+q^2(w-w_*)^2/64\le C q^2|y-2|+Cq^3 .
\]
It follows first that $y-2=O(q)$ and then that $w-w_*=O(\sqrt q)$. Equation \eqref{square} proves the last assertion.
\end{proof}

\subsection{A signed density for the Laplace exponent}\label{sec:density}

Write $a=1/2$ and $b_1=3$. All constants in the next estimates can be chosen uniformly for $\mu$ in a fixed compact interval about $\mi$.
\begin{lemma}\label{lem:jump}
There is a continuous real function $V_q$ on $(0,\infty)$ with $\int_0^\infty(1\wedge t)|V_q(t)|\,\dd t<\infty$ and
\begin{equation}\label{jump}
 \frac{H(z)}{q^4}=\int_0^\infty (1-e^{-zt}) V_q(t)\,\dd t,\qquad z>0.
\end{equation}
For small positive $q$ one has
\begin{align}
 V_q(t)&=V_0(t)+O(q),\qquad V_0(t)=\frac{(t-2)^2}{8t^2}
 \quad\text{locally uniformly on }(0,\infty),\label{Vlim}\\
 V_q&\ge0\text{ off }[a,b_1],\qquad
 V_q(t)\asymp(1+\eta^{1/d}t)^{-1-b}\quad(t\ge b_1),\label{Vpos}\\
 m_q&:=\int_0^a tV_q(t)\,\dd t=q^{-4}+O(1),\qquad
 \int_0^a t^2 V_q(t)\,\dd t\le C.\label{Vmom}
\end{align}
In addition, $B$ is the Laplace transform of $\delta_0+B_q(t)\,\dd t$ with
\begin{equation}\label{bcomp}
 B_q(t)\asymp \eta\,t^{d-1}(1+\eta^{1/d}t)^{-d/2}\qquad(t>0).
\end{equation}
The two constants implicit in \eqref{bcomp} are positive and independent of $q,t$.
\end{lemma}
\begin{proof}
Let $h(z)=z^p(1+z^{-d})^{1/2}$ and $R(z)=(1+z^{-d})^{1/2}-1$. Define $tV(t)$ and $D_0(t)$ by inverting $h'(z)$ and $R(z)$, respectively. For $t>0$ the contours of Section~\ref{sec:window} can be used, with any positive radius. Indeed at infinity $h'=O(|z|^{p-1})$ and $R=O(|z|^{-d})$. For $p<1$ one can verify the inversions by Laplace transformation and Cauchy's formula. Scaling gives
\begin{equation}\label{scal}
 V_q(t)=\eta^{(p+1)/d-2}V(\eta^{1/d}t),\qquad
 B_q(t)=\eta^{1/d}D_0(\eta^{1/d}t).
\end{equation}
To see the scaling, put $\kappa=\eta^{1/d}$ so that $H(z)=\kappa^p h(z/\kappa)$ and $B(z)-1=R(z/\kappa)$. The differentiated identity in \eqref{jump} follows from the first formula. The estimates below imply $\int (1\wedge t)|V_q(t)|\,\dd t<\infty$, so integration from zero and $H(0+)=0$ give \eqref{jump}.

\step{Small times}
For $w=\eta t^d$ we have
\[
 V_q(t)=\eta^{-2}t^{-1-p}F(w),\qquad
 F(w)=\sum_{k\ge0}\frac{(p-kd)\binom{1/2}{k}}{\Gamma(1-p+kd)} w^k.
\]
This follows by termwise transformation of $tV_q(t)$ for large positive $z$, where absolute convergence reduces to a binomial series. The series for $F$ is locally uniformly convergent in $w$ for nearby parameters, by growth of the gamma function. Its first three coefficients are
\[
 c_0=\lambda\eta^2/2+O(\eta^4),\quad
 c_1=-\eta/2+O(\eta^2),\quad c_2=1/8+O(\eta).
\]
The remainder is $O(w^3)$ for small $w$. This proves \eqref{Vlim}. For $0<t\le a$ the constant term dominates the linear term since $t^d\le1/2$ and $\lambda\to1$, and the quadratic term dominates the remainder. The terms after $c_0$ contribute at most $C t^{d-1-p}$ in absolute value to $V_q$ on this interval. Their first moment is bounded, while the first moment from $c_0$ is
\[
 \frac{p\,a^{1-p}}{\eta^2\Gamma(2-p)}=q^{-4}+O(1).
\]
The second moment is bounded as well. This proves \eqref{Vmom}.

If $t\ge T$ with $T$ a sufficiently large fixed number and $w\le w_0$ with $w_0$ sufficiently small, then $w\ge T\eta$. The positive quadratic term dominates both $|c_1|w$ and the cubic remainder. Hence $V_q(t)\asymp t^{2d-1-p}$ there, uniformly comparable to one since $2d-1-p=O(\eta)$ and $t\le(w_0/\eta)^{1/d}$. On $[3,T]$ use \eqref{Vlim}. Similarly, by the binomial expansion of $R$ and inversion,
\[
 D_0(t)=\frac{t^{d-1}}{2\Gamma(d)}+O(t^{2d-1})\qquad(t\downarrow0)
\]
uniformly for the parameters considered here.

\step{Large times in the unscaled variables}
At zero in the closed sector of Section~\ref{sec:window},
\[
 h'(z)=b z^{b-1}+O(|z|^{b+d-1}),\qquad
 R(z)=z^{-d/2}-1+O(|z|^{d/2}).
\]
Uniformly for $t\ge1$, contour inversion yields
\begin{align*}
 tV(t)&=b\,t^{-b}/\Gamma(1-b)+O(t^{-b-d}),\\
 D_0(t)&=t^{d/2-1}/\Gamma(d/2)+O(t^{-1-d/2}).
\end{align*}
Indeed use radius $1/t$, integrate the errors up to a small fixed radius after rescaling by $t$, and bound the remaining rays by exponential decay for large $t$. The constant term in $R$ contributes zero. These estimates give positivity for sufficiently large arguments.

\step{Intermediate times}
The two contour inverses are continuous in $(p,d)$ up to $(1,1)$ on each compact subinterval of $t>0$, by dominated convergence. At the limiting parameters
\begin{align*}
 \sqrt{z(z+1)}&=z+\tfrac12-\frac1\pi\int_0^1\frac{\sqrt{u(1-u)}}{z+u}\,\dd u,\\
 \sqrt{1+z^{-1}}-1&=\frac1\pi\int_0^1\frac{\sqrt{(1-u)/u}}{z+u}\,\dd u.
\end{align*}
Both identities follow by $u=\sin^2\theta$ for positive $z$. Differentiating the first and inverting, the constant derivative of $z$ drops out for $t>0$. The remaining two inverses are strictly positive. Thus positivity persists on every fixed compact interval for nearby parameters. Together with \eqref{scal} this proves \eqref{Vpos} and \eqref{bcomp}, since $\eta^{(p+1)/d-2}\to1$ and $D_0(t)\asymp t^{d-1}(1+t)^{-d/2}$.

\end{proof}

\begin{corollary}\label{cor:strictwave}
For the orders in this scaling, \eqref{vertical} is strict whenever $q>0$ is sufficiently small.
\end{corollary}
\begin{proof}
By \eqref{jump} and analytic continuation to the right half-plane,
\[
 q^{-4}\big(\Rr H(s+\ii y)-H(s)\big)
 =\int_0^\infty e^{-st}(1-\cos(yt))V_q(t)\,\dd t .
\]
By \eqref{Vlim} and \eqref{Vpos}, $V_q$ is bounded below by a fixed positive constant on $[3/4,5/4]$, and its negative part is bounded by $Cq$ and supported in $[7/4,9/4]$. On the first interval the integral of $1-\cos(yt)$ is at least $c\min\{y^2,1\}$ for all $y>0$. This follows from the Taylor expansion at zero, strict positivity on compact positive intervals of frequencies and the limit $1/2$ at infinity. On the second interval the integrand $1-\cos(yt)$ is at most $C\min\{y^2,1\}$. The displayed difference is therefore bounded below by
\[
 (c e^{-5s/4}-Cq e^{-7s/4})\min\{y^2,1\}>0.
\]
Rescaling the arguments proves the assertion for $h$.
\end{proof}

\subsection{Convolution powers of the signed part}\label{sec:split}
Regard densities as measures on $[0,\infty)$ and write
\[
 S=V_q\one_{(0,a)},\qquad D=V_q\one_{[a,b_1]},\qquad
 U=V_q\one_{(b_1,\infty)}.
\]
By Lemma~\ref{lem:jump}, $S,U$ are positive and $D,U$ are finite, with $D$ possibly signed. For a finite signed measure $F$, put
\[
 E_X(F)=\delta_0+\sum_{n\ge1}\frac{X^n}{n!}F^{*n}.
\]
This converges in total variation. Let $\rho_X$ be the probability measure with transform
\[
 \widehat\rho_X(z)=\exp\left(-X\int_0^a(1-e^{-zt})S(t)\,\dd t\right).
\]
It exists by the Bernstein representation theorem \cite{SSV}, or by truncation at zero. Define
\[
 M_X=(\delta_0+B_q(t)\,\dd t)*E_X(D),\qquad N_X=\rho_X*M_X .
\]
By \eqref{jump} the inverse for amplitude $B$ in \eqref{test} is
\begin{equation}\label{factor}
 e^{-X\int_a^\infty V_q(t)\,\dd t}\,N_X*E_X(U).
\end{equation}

\step{All large values of $X$}
For $n=2,3$, $D^{*n}\ge0$ when $q$ is sufficiently small. To see this, fix $\delta=1/20$. All negative values of $D$ lie in $[2-\delta,2+\delta]$ by \eqref{Vlim}, and $\|D_-\|_\infty\le Cq$. Any negative contribution to $D^{*n}$ must occur in
\[
 [2-\delta+(n-1)a,\ 2+\delta+(n-1)b_1]\subset(na,nb_1).
\]
The convolution powers converge uniformly there to those of $V_0\one_{[a,b_1]}$, by uniform convergence of the compactly supported densities. The limiting powers are continuous and strictly positive throughout $(na,nb_1)$ since the density is positive almost everywhere on its interval. Thus all powers from the second on are nonnegative, using $n=2i+3j$.

In particular $D^{*2}$ is bounded below by a positive constant on $[2-\delta,2+\delta]$. Choose $W>w_*+1$ large and fixed so that $XD+X^2D^{*2}/2\ge0$ whenever $X\ge Wq$. Then \eqref{factor} is nonnegative in that entire range.
Restoring $z^{p-1}$ by convolution with $g(t)=t^{-p}/\Gamma(1-p)$ gives strict positivity at every positive time for $X\ge Wq$. Indeed the factors besides $\rho_X$ in \eqref{factor} each contain a positive atom at zero, and $\rho_X$ charges every neighborhood of zero by sublinear growth of its Laplace exponent. The convolution with $g$ thus has a positive lower bound near each positive time.

\subsection{Positivity outside the critical interval}\label{sec:exclude}

\begin{lemma}\label{lem:exclude}
For the fixed $W$ chosen above and small $q>0$, the inverse in \eqref{test} with $A=H/z$ is strictly positive for all $X>0$ and $t>0$ except possibly when $X\le Wq$ and $3/2<t-X/q^4<5/2$.
\end{lemma}
\begin{proof}
Suppose $0<X\le Wq$. Set $\tau=X/q^4$ and $J=[2-1/20,2+1/20]$. First consider $M_X=\delta_0+m_X(t)\,\dd t$ from Section~\ref{sec:split}. The nonnegative higher powers of $D$ give
\[
 m_X\ge B_q+XD-XB_q*D_-\ge \tfrac12 B_q+XD.
\]
For the last inequality use \eqref{bcomp}, which gives $B_q(t-u)\le C B_q(t)$ when $0<u<t$, $u\le3$, since $d\ge1$. Also $\|D_-\|_1\le Cq$. Thus
\[
 m_X(t)\ge-CXq\one_J(t).
\]
The same translation bound from \eqref{Vpos} gives $U(t-u)\le C U(t)$ for $u\in J$, with zero extension. Hence $M_X*U\ge U-CXq\one_J*U\ge0$, and all convolutions with higher powers of $U$ are nonnegative too. In particular $M_X*E_X(U)\ge M_X$.

\step{The full amplitude}
Write $n_X$ for the density of $g*M_X*E_X(U)$, where $g(t)=t^{-p}/\Gamma(1-p)$ for $t>0$ and zero otherwise. With $\delta=1/10$, we have
\begin{align}
 n_X(t)&\ge-CXq\one_{[2-\delta,2+\delta]}(t),\label{minor}\\
 n_X(t)&\ge c X\quad(t\in [2-2\delta,2-\delta]\cup[2+\delta,2+2\delta+a]).\label{bands}
\end{align}
Indeed $n_X\ge g+g*m_X$. On the enlarged interval $\int_0^{2+\delta}g$ is bounded uniformly. Outside it, $g*\one_J\le C g$ by separation from $J$ on its right, or zero contribution on its left. Hence $n_X\ge g/2$ at positive times outside the interval. On the bands in \eqref{bands}, for $0<u<1/40$, $m_X(t-u)\ge cX$ by \eqref{Vlim} since $t-u$ stays in a compact subset of $(a,b_1)$ separated from 2. This yields \eqref{bands} because $\int_0^{1/40}g\to1$ and the negative contribution has already been absorbed by $g/2$.

\step{Small jumps}
Let $R$ have law $\rho_X$. This law has a bounded continuous density for fixed $q,X>0$. Indeed $S(u)\ge c_q u^{-1-p}$ near zero by Section~\ref{sec:density}. Integrating $1-\cos(\xi u)$ over $1<|\xi|u<2$ shows characteristic function decay at least as fast as $e^{-c_q'X|\xi|^p}$ for large $|\xi|$. Thus $\EE n_X(t-R)$ is continuous by local integrability and is the full inverse up to a positive constant.

\step{A concentration estimate using only bounded jumps}
Set $m=\EE R=Xm_q=\tau+O(X)$. For bounded Lipschitz $f$,
\begin{equation}\label{bias}
 \EE[(R-m)f(R)]
 =X\int_0^a u S(u)\EE[f(R+u)-f(R)]\,\dd u.
\end{equation}
Indeed differentiating the Laplace transform gives $t\rho_X(\dd t)=X\rho_X*(uS(u)\,\dd u)$ by uniqueness. Both sides are finite measures by \eqref{Vmom}.

For $\ell+\delta\le m-1/5$, choose $f$ equal to one up to $\ell$, linear down to zero at $\ell+\delta$, and zero thereafter. Using the negative of \eqref{bias} and the Lipschitz bound $1/\delta$ gives
\[
 \tfrac15\PP(R\le \ell)\le C X\PP(\ell-a\le R\le \ell+\delta).
\]
For small $q$, absorb the contribution from $R\le \ell$ on the right. For $\ell-\delta\ge m+1/5$ use the increasing ramp from zero to one on $[\ell-\delta,\ell]$, bounding its difference by $(u/\delta)\one_{[\ell-\delta-a,\ell]}(R)$. Bounding the part with $R\ge \ell$ by its probability and absorbing it gives the second estimate below. In summary,
\begin{align}
 \PP(R\le \ell)&\le C X\PP(\ell<R\le \ell+\delta)
 &&(\ell+\delta\le m-1/5),\label{left}\\
 \PP(R\ge \ell)&\le C X\PP(\ell-\delta-a\le R<\ell)
 &&(\ell-\delta\ge m+1/5).\label{right}
\end{align}
\step{Application on both sides}
For $t-\tau\le3/2$ take $\ell=t-2+\delta$. Then $\ell+\delta\le m-1/5$ for small $q$. By \eqref{minor}--\eqref{bands} and \eqref{left},
\[
 \EE n_X(t-R)\ge cX\PP(\ell<R\le \ell+\delta)-CXq\PP(R\le \ell)\ge0.
\]
When $\ell>0$, $\PP(R\le \ell)>0$ and the last inequality is strict by \eqref{left} for small $q$. When $\ell\le0$ and $t>0$ use $n_X\ge g/2$ for $0<t-R<2-\delta$ and $\PP(0<R<t)>0$.
For $t-\tau\ge5/2$ let $\ell=t-2-\delta$. Then $\ell-\delta\ge m+1/5$. For $\ell-\delta-a\le R<\ell$ the argument $t-R$ belongs to the second band in \eqref{bands}. Thus
\[
 \EE n_X(t-R)\ge cX\PP(\ell-\delta-a\le R<\ell)-CXq\PP(R\ge \ell)\ge0.
\]
This is strict as well. The estimate \eqref{right} absorbs the negative contribution using at most half the positive band bound. For $R$ sufficiently near zero the argument is strictly above $2+\delta$ and the retained contribution is positive. This proves that every nonpositive point must belong to the interval of Lemma~\ref{window}. The case $X=0$ follows from Lemma~\ref{end}.

\end{proof}

\subsection{The unique minimum and the order boundary}\label{sec:contact}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $A=H/z$ in \eqref{test}. Near $w=w_*$, $v=v_*$ define
\[
 F(q,\mu,w,v)=q^{-2}J_A(qw,2+qv)
 =\frac{(w-w_*)^2}{64}+q R(q,\mu,w,v).
\]
The functions $F,R$ are smooth up to $q=0$ from the right. To justify this, in the contour of Section~\ref{sec:window} expand the numerator defining $P_q$ at zero with its integral remainder. Every fixed number of real parameter derivatives of $P_q$ and $A$ is bounded by a polynomial in $|z|$ and $1+\log|z|$, since $p\le1$, $d\ge1$ and $|q^2 z^{-d}|\le q^2$. The bound on $\Rr P_q$ in that section then permits differentiation to all orders under the integral. The divisions by $q^2$ and $q$ are removable by Taylor's formula with integral remainder and \eqref{expansion}. For each $q>0$ the functions are real analytic in all variables locally. Indeed $\Rr p<1$ persists on a small complex neighborhood, and the coefficient of $z$ in the full exponent is near the positive time $X/q^4+y$. Its negative real contribution on the rays dominates the sublinear power term.

Equation \eqref{square} gives
\[
 R(0,\mu,w_*,v)=\sqrt2\left(\frac{(v-v_*)^2}8+\frac{\mu-\mi}2\right).
\]
Solve $F_w=0$ and $R_v=0$. At $(0,\mi,w_*,v_*)$ the derivative in $(w,v)$ is lower triangular with diagonal $1/32,\sqrt2/4$. The implicit function theorem gives a unique smooth branch $(w(q,\mu),v(q,\mu))$, with $w-w_*=O(q)$. The one-sided version follows, for example, by extending to any finite order across zero by linear combinations of reflected arguments with matching derivatives, then using uniqueness. For positive small $q$ the Hessian in $(w,v)$ is positive definite on a fixed convex neighborhood, since
\[
 F_{ww}=1/32+O(q),\qquad F_{wv}=O(q),\qquad F_{vv}=q R_{vv}\ge c q.
\]
By Lemmas~\ref{window} and~\ref{lem:exclude}, all nonpositive points lie inside this neighborhood for $q$ sufficiently small and $\mu$ sufficiently close to $\mi$. Otherwise a violating sequence with $q\downarrow0$, $\mu\to\mi$ would contradict localization.

The value of $F$ on the critical branch divided by $q$ is smooth up to zero with value $(\mu-\mi)/\sqrt2$ there. Its derivative in $\mu$ is positive nearby. The implicit function theorem gives a unique zero $\mu(q)$ with $\mu(0)=\mi$. This proves the sign comparison locally and the unique contact. The coordinate changes in $(x,t)$ are invertible at fixed orders, and the factors removed from the kernel are positive. Hence the Hessian at the original zero is positive definite. Just below the threshold value of $\mu$ the negative sublevel lies strictly inside the convex neighborhood and has a smooth simple closed boundary by strict convexity and the implicit function theorem.

\step{Returning to the original rays}
Let $E(q)=q^4-\sqrt2 q^5+q^6\mu(q)$. The critical curve is
\[
 (\alpha,\beta)=(2-E(q),1-q^2-E(q)),\qquad
 \ell=1-2r=\frac{2q^2+E(q)}{2-E(q)}.
\]
The map $q\mapsto\sqrt{\ell}$ is smooth up to zero with derivative one there, and analytic for positive $q$. Hence every ray sufficiently close to $1/2$ from the left meets the curve once near the endpoint. On such a ray $\eta=\ell-(1-r)\eps$, and $E(\sqrt\eta)$ is strictly increasing in small $\eta>0$. Thus increasing $\alpha$ crosses into the negative side transversally. The local sign test and the ray property of Section~\ref{sec:order} identify this curve with the actual threshold. They also extend the sign test to all nearby pairs on the side $\eta>0$, by comparing with the unique intersection on the same ray.

Finally $\eta=\ell-\ell^2/2+O(\ell^{5/2})$, so substitution gives the expansion in Theorem~\ref{main}. A smooth function of $\sqrt{\ell}$ with the displayed expansion has a second derivative in $\ell$ equal to $-2+(15\sqrt2/4)\sqrt{\ell}+O(\ell)$ for $A$. The remainder is $\ell$ times a smooth function of $\sqrt{\ell}$ by smooth division. This proves the sharp H\"older assertion. The sign comparison is precisely \eqref{eq:wavealt}, and \eqref{vertical} is strict by Corollary~\ref{cor:strictwave}.
\end{proof}
In particular, the vertical inequality alone cannot characterize $\Pos$ on the whole order domain. For fixed small $q>0$ and $\mu$ slightly below $\mu(q)$, a negative value coexists with the strict inequality at every positive frequency.

\subsection{Obstructions to finite criteria}\label{sec:obstruct}
\begin{proof}[Proof of Theorem~\ref{nogo} using \eqref{eq:wavealt}]
Use $q>0$, $\eta=q^2$ and $\eps=q^4+v q^5$. For each fixed $v>-\sqrt2$ we are in $\Pos$ for small enough $q$, and for $v<-\sqrt2$ we are outside. Orient all simultaneous inequalities as $F\ge0$ or $F>0$. Discard identically zero weak inequalities. For a nonzero analytic germ, expanding in $(\eta,\eps-\eta^2)$ gives
\[
 F=q^m P(v)+O_v(q^{m+1}),\qquad
 P(v)=\sum_{2i+5j=m}c_{ij}v^j\not\equiv0 .
\]
All powers of $v$ have the same parity because $j\equiv m\pmod 2$. Since $P\ge0$ on $(-\sqrt2,\infty)$, it cannot be odd. It is even and nonnegative on all of $\RR$. Choose $v<-\sqrt2$ avoiding the finitely many roots of all these leading polynomials. All inequalities hold strictly for small $q$, a contradiction.

For the second claim use $\eps=q^4-\sqrt2 q^5+\mu q^6$ instead. Every nonzero polynomial in the two orders with real algebraic coefficients becomes a polynomial in $(q,\mu)$ with a nonzero leading coefficient in $q$ belonging to $\overline{\mathbb Q}[\mu]$. This also works for analytic germs with algebraic Taylor coefficients. Each power of $q$ collects only finitely many terms, giving a polynomial in $\mu$. The image of the substitution for $q>0$ contains an open set arbitrarily close to the endpoint, so a nonzero germ cannot vanish identically after substitution. By transcendence of $\pi$, the number $\mi$ is transcendental. No such leading coefficient vanishes at $\mi$. Choose two fixed values on opposite sides sufficiently close to $\mi$ that all leading signs agree. For sufficiently small $q$ the complete lists of signs agree, contradicting Theorem~\ref{main}. Real radicals can be encoded by polynomial equations and sign restrictions with auxiliary variables, then eliminated by real quantifier elimination \cite{BCR}.
\end{proof}

\subsection{The size of the first negative component}\label{sec:size}
Fix $0<r<1/2$ sufficiently close to $1/2$, take $c=1$, and write $g_a(x,t)=G_{a,ra,1}(x,t)$. Let $a_*=A(r)$ and let $z_*=(x_*,t_*)$ be the unique contact in the open quadrant. Write
\[
 H=\nabla^2_{x,t} g_{a_*}(z_*),\qquad
 \kappa=-\partial_a g_a(z_*)|_{a=a_*},\qquad
 \sigma=H_{tt}-H_{xt}^2/H_{xx}.
\]
\begin{corollary}\label{rate}
Both $\kappa$ and $\sigma$ are strictly positive. For $\Delta\downarrow0$ the maximal loss of contractivity from Section~\ref{sec:normloss} satisfies
\[
 \mathcal D(a_*+\Delta,r)\sim
 \frac{16}{3}\sqrt{\frac{2}{H_{xx}}}\,\kappa^{3/2}\Delta^{3/2}.
\]
Moreover
\[
 \int_0^\infty\int_\RR (g_{a_*+\Delta}(x,t))_-\,\dd x\,\dd t
 \sim\frac{2\pi\kappa^2}{\sqrt{\det H}}\,\Delta^2.
\]
\end{corollary}
\begin{proof}
Positive definiteness gives $\sigma>0$. For the order derivative, the critical value in Section~\ref{sec:contact} divided by $q$ has positive derivative in $\mu$ and vanishes at $\mu(q)$. On the ray,
\[
 \mu-\mu(q)=\frac{2-a-E(\sqrt\eta)}{\eta^3},\qquad
 \eta=(1-r)a-1 .
\]
At the contact its derivative in $a$ is strictly negative because $E$ is increasing. All removed factors are positive and the space--time gradient vanishes. Differentiating along the critical branch thus gives $\kappa>0$ at the fixed point as well.

The negative component is confined to a ball of radius $O(\sqrt\Delta)$ about $z_*$. Indeed localization and strict convexity in Section~\ref{sec:contact} give a uniform quadratic lower bound about the moving critical point in the transformed coordinates. That point moves by $O(\Delta)$ and the critical value is $O(\Delta)$ for fixed $r$. The affine coordinate changes and their inverses are uniformly bounded locally for this $r$.

Set $(x,t)=z_*+\sqrt\Delta(\xi,\tau)$. Uniformly on bounded sets,
\[
 \Delta^{-1}g_{a_*+\Delta}(x,t)
 =-\kappa+\tfrac12(\xi,\tau)H(\xi,\tau)^{\mathsf T}+o(1).
\]
After taking negative parts the support is in a common compact set of rescaled coordinates in the positive quadrant. The rescaled negative region therefore approaches the ellipse
\[
 H_{xx}\left(\xi+\frac{H_{xt}}{H_{xx}}\tau\right)^2+\sigma\tau^2<2\kappa
\]
in the sense of convergence of its indicator away from the ellipse boundary. At a fixed rescaled time $\tau$ the integral of the limiting negative part over $\xi$ equals
\[
 \frac43\sqrt{\frac{2}{H_{xx}}}
 \left(\kappa-\frac{\sigma\tau^2}{2}\right)_+^{3/2}.
\]
The convergence of these spatial integrals is uniform in $\tau$, so their maxima converge. The factor four in the norm excess relative to the positive half-line integral comes from evenness and mass one. This proves the first formula. Integration over both coordinates and the change of variables by $H^{1/2}$ give $\pi\kappa^2/\sqrt{\det H}$ on the positive half-line before the symmetry factor two.
\end{proof}

\section{The boundary near the orders (1,0)}\label{sec:lower}

We turn to Theorem~\ref{lowermain}. We first find the leading term of $B(r)-1$ by inverting $h'$. For $A(r)$ the vertical inequality supplies an upper bound. The main issue is to prove positivity of the kernel all the way up to the curve of first vertical contact.

\subsection{The signaling threshold}\label{sec:bern}
Write $\alpha=1+\delta$, $\beta=2b$, $d=1+\delta-2b$. For fixed $K>0$ put $\delta=K\beta\log(1/\beta)$ and let $\beta\downarrow0$. If $\mathfrak{d}(t)$ is the inverse of $h'$, then uniformly for $t\ge1$,
\begin{equation}
 \mathfrak{d}(t)=\frac{e^{-t}}{2\sqrt{\pi t}}+
 \frac{b t^{-b}}{\Gamma(1-b)}
 +\frac{(b+d)t^{-b-d}}{2\Gamma(1-b-d)}
 +O\big(\delta(1+\log t)t^{-2}\big).\label{low}
\end{equation}
To see this, subtract $b z^{b-1}+(b+d)z^{b+d-1}/2$ from $h'(z)$, and subtract the corresponding remainder at $(1,0)$. In a fixed sector of angle $2\pi/3$ the resulting difference is $O(\delta |z|(1+|\log z|))$ at the origin. Expand $z^b(1+z^d)^{1/2}$ through the first two terms, differentiate and apply the mean value theorem along the segment from $(1,0)$, where $b+2d\ge2$ throughout. The outer rays have at most polynomial growth times $O(\delta)$ by order differentiation. Invert at radius $1/t$ as before. The inverse at the limiting orders is that of $1/(2\sqrt{1+z})$ and the subtracted constant at those orders contributes zero. This proves \eqref{low}.

Set $L=\log(1/\beta)$. The third coefficient in \eqref{low} is $-(1+o(1))\delta/2$. For $K<1$ fix $K<k<1$. At $t\ge kL$ the magnitude of the third term divided by the second is at most $K/k+o(1)$ and the remainder divided by the second term is $o(1)$. For $1\le t\le kL$ the first term dominates all errors since $e^{-kL}/\sqrt L\gg\delta$. On $0<t\le1$ positivity follows by continuity on compact intervals and the uniform small-time formula
\[
 \mathfrak{d}(t)=t^{-p}\left(p/\Gamma(1-p)+O(t^d)\right)
\]
from the same contour after expanding at infinity. Thus $h$ is Bernstein. For $K>1$ take $1<k<K$ and $t=kL$. The first term is $o(\beta)$ and $2\mathfrak{d}(t)/\beta\to1-K/k<0$, excluding the Bernstein property by uniqueness of the Laplace transform. Each curve $\delta=K\beta\log(1/\beta)$ meets each sufficiently small ray once near the endpoint since $\beta/(1+\delta)$ increases there. Squeezing proves $B(r)-1\sim r\log(1/r)$.

\subsection{Uniform control of large frequencies}\label{sec:tail}

We now study the Cauchy kernel. In the notation of Section~\ref{sec:cone}, use
\[
 \delta=\alpha-1,\qquad \beta=\lambda\delta^2,\quad b=\beta/2,\quad
 u=\frac{s^d}{1+s^d},\qquad H_u(z)=z^b\sqrt{1+u(z^d-1)} .
\]
Then $h(sz)=h(s)H_u(z)$. Set $m=H_u'(1)=b+ud/2$ and
\[
 \Psi_u(w)=H_u(1+w)-1-mw.
\]

When $\delta$ and $u$ are both small, the loss of real part on a vertical line has size $\delta^2+u^2$ on bounded frequency intervals away from its zeros. The next estimate controls the unbounded part of the contour on the same scale.
Throughout the proof of this estimate $\lambda$ lies in a fixed compact subinterval of $(0,\infty)$. Set $\rho^2=\delta^2+u^2$.
\begin{lemma}\label{tail}
There are $c_0>0$, $R_0>1$ such that, for all sufficiently small $\delta>0$, all $u\in[0,1]$ and $w=R e^{\ii\theta}$ with $R\ge R_0$, $\pi/2\le |\theta|\le 2\pi/3$,
\[
 \Rr\Psi_u(w)\ge c_0\rho^2\log R .
\]
\end{lemma}
\begin{proof}
Argue along sequences $\delta\downarrow0$, $R\to\infty$, passing to subsequences. A sequence on which the quotient tends to zero or has nonpositive upper limit would contradict the estimates below. By conjugation take $\theta>0$. Write $z=1+w$, $T=|z|\sim R$, $J=-\Rr w\ge0$ and $V=uT^d$. In this sector
\[
 \Rr H_u(z)\ge c T^b\sqrt{1-u+V}
\]
by projection onto the angular bisector and $|\arg H_u|\le (\alpha/2)|\arg z|$. If $V\to\infty$, this proves the claim because $T^b\gtrsim\delta^2\log T$, $V^{1/2}\gtrsim u^2\log T$ for large $T$, and $mJ\ge0$.

Suppose $V\to V_0\in(0,\infty)$ and $\theta\to\theta_0$. Then $u\to0$. If $b\log T\to\infty$ the same sector bound works. Otherwise pass to $T^b\to B\ge1$. If $\theta_0=\pi/2$ the lower limit is at least $B\Rr\sqrt{1+\ii V_0}-1>0$. If $\theta_0>\pi/2$ and $bT\to\infty$ use $mJ\to\infty$. In the remaining case $bT$ is bounded, so $\delta\log T\to0$, $B=1$, $uR\to V_0$. The lower limit is at least
\[
 \Rr\big(\sqrt{1+Z}-1-Z/2\big)>0,\qquad Z=V_0e^{\ii\theta_0}.
\]
Indeed the expression in parentheses equals $-(\sqrt{1+Z}-1)^2/2$. The argument of $Z/(1+\sqrt{1+Z})$ lies strictly between $\theta_0/2$ and $\theta_0$. The denominator $\rho^2\log R$ stays bounded in the cases with bounded $b\log T$.

It remains to consider $V\to0$. The binomial expansion gives
\begin{align*}
 \Psi_u(w)={}& z^b-1-bw
 +\frac{u}{2}(z^{d+b}-z^b-dw)\\
 &-\frac{u^2}{8}z^b(z^d-1)^2+O(T^bV^3).
\end{align*}
The quadratic term has real part at least $cT^bV^2$ since $\cos(2\theta)\le-1/2$ on this sector and $2d+b\to2$. The first term has real part at least $(T^b-1)/2+bJ$ since $1-\cos(b\arg z)=O(b^2)$. Put $\gamma=d+b-1=\delta-b>0$. The linear bracket equals
\[
 z(z^\gamma-1)-(z^b-1)-(d-1)w.
\]
Its real part is at least
\[
 -J(T^\gamma-1)-C\delta T^{1+\gamma}-(T^b-1).
\]
This follows by separating the real and imaginary parts of $z$ and using $|1-\cos(\gamma\arg z)|\le C\delta^2$, $|\sin(\gamma\arg z)|\le C\delta$. Since $u\to0$, division by $T^b$ gives
\[
 \frac{\Rr\Psi_u(w)}{T^b}\ge
 c\big(1-T^{-b}+bJT^{-b}+V^2\big)
 -C V\delta\left(1+\frac JT\log T\right).
\]
Young's inequality absorbs half of the $V^2$ term. The cost is
$O(\delta^2+\delta^2(J/T)^2\log^2 T)$, which is little-oh of $1-T^{-b}+bJT^{-b}$. Indeed $1-T^{-b}\gtrsim\min(1,b\log T)$ and the second cost divided by $bJT^{-b}$, when $J>0$, is $O(T^{b-1}\log^2T)$. Multiplying back proves the assertion since $T^b-1\ge b\log T$ and $V^2\ge u^2 T^{2d}$.
\end{proof}

\step{Compact frequencies}
For $z=1+w$ and $\rho\to0$, Taylor expansion gives, locally uniformly away from the cut and with all $w$-derivatives,
\begin{equation}\label{exp}
 -\Psi_u(w)=\frac{\lambda\delta^2}2(w-\log z)
 +\frac{u\delta}2(w-z\log z)+\frac{u^2}8w^2+O(\rho^3).
\end{equation}
The expansion is taken at $(\delta,u)=(0,0)$. The error vanishes to second order at $w=0$ since each term has this property.

\subsection{The curve of first vertical contact}\label{sec:vertical}
Put $f(y)=D(y)^2/(y^2L(y))$. Its derivative has the sign of
\[
 H(y)=2(1+y^{-2})L(y)^2-D(y).
\]

There is exactly one zero $y_0>0$ of $H$, and it is simple. Indeed, with $x=\log(1+y^2)$,
\begin{align*}
 y^4(1+y^2)H''(y)
 &=3(e^x-1)^2-2x(e^x-1)(e^x+2)+3x^2 e^x\\
 &=\sum_{n\ge3}\big[(3-n)2^n+3n^2-5n-6\big]\frac{x^n}{n!}.
\end{align*}
The coefficients for $n=3,4$ are positive and all subsequent ones negative. The last assertion follows at $n=5$ and by induction since the exponential term grows faster than a factor of two, and the quadratic grows by less than two. Dividing the series by $x^4$ yields a strictly decreasing function from $+\infty$ to $-\infty$. Thus $H''$ changes sign once. Since $H(0)=H'(0)=0$ by extension, $H'\to-\pi/2$ and $H\to-\infty$, the claim follows. In particular $f''(y_0)<0$ and $\lambda_0>f(0+)=1/2$.

In fact $y_0>6$ and $\lambda_0<7/10$. We have $9/5<L(6)<181/100$ from $\log37=5\log2+\log(37/32)$, using
\[
 0<\log\frac{1+t}{1-t}-2(t+t^3/3+t^5/5)
 <\frac{2t^7}{7(1-t^2)}
\]
at $t=1/3,5/69$. Also $\arctan6<11/7-1/6+1/648<141/100$, hence $H(6)>0$. At the root, $\lambda_0=4(1+y_0^{-2})^2 L(y_0)^3/y_0^2$. The expression on the right decreases for $y\ge6$ since $3/L<2$ there. The upper bound for $L(6)$ now gives $\lambda_0<7/10$.

\begin{proposition}\label{prop:contactsmall}
There are real analytic functions $\lambda_{\rm v}(\delta),v(\delta),y(\delta)$ near $\delta=0$ with values $\lambda_0,2D(y_0)/y_0^2,y_0$ at zero, where $y_0$ is the unique maximizer in \eqref{eq:lambda}. For $\lambda$ in any fixed compact subinterval of $(0,\infty)$ and all sufficiently small $\delta>0$, \eqref{vertical} holds if and only if $\lambda\ge\lambda_{\rm v}(\delta)$. At equality the unique positive contact in normalized coordinates is $u=\delta v(\delta)$ and $\tau/s=y(\delta)$.
\end{proposition}
\begin{proof}
Set $u=\delta v$, $w=\ii y$ and $F=\delta^{-2}\Rr\Psi_{\delta v}(\ii y)$. This quotient has a real analytic extension at $\delta=0$ locally for finite $v,y>0$. There
\begin{align}
 F(0,\lambda,v,y)
 &=\frac12\left(\lambda L-vD+v^2y^2/4\right)\notag\\
 &=\frac{y^2}8\left(v-\frac{2D}{y^2}\right)^2
 +\frac{L}2(\lambda-f(y)).\label{lim}
\end{align}
At $\lambda=\lambda_0$ its unique zero is $(v_0,y_0)$ with $v_0=2D(y_0)/y_0^2$. The Hessian in $(v,y)$ is positive definite and $F_\lambda=L(y_0)/2>0$. By the analytic implicit function theorem,
\[
 F=F_v=F_y=0
\]
defines unique real analytic functions $\lambda_{\rm v}(\delta),v(\delta),y(\delta)$ near these values. This gives a local nonnegative minimum of height zero.

\step{Global verification}
First consider a sequence of nonpositive gaps at positive frequencies with $\delta\downarrow0$ and $\lambda\to\bar\lambda\ge\lambda_0$. Lemma~\ref{tail} bounds $y$. If $u\to u_*>0$ the limiting symbol is $\sqrt{1+u_*w}$ at $1+w$. Its vertical gap is positive for $y>0$ and remains positive after division by $y^2$ at zero.

If $u\to0$, divide the gap by $\rho^2$ in \eqref{exp}. When $u/\delta\to v<\infty$ its limit is \eqref{lim} at $\bar\lambda$ divided by $1+v^2$. When $u/\delta\to\infty$ the limit is $y^2/8$. Convergence holds also after division by $y^2$ at zero, where the first normalized limit is
\[
 (\bar\lambda/4-v/4+v^2/8)/(1+v^2)>0 .
\]
Thus a nonpositive gap with $\lambda\ge\lambda_{\rm v}(\delta)$ would have to approach the contact. There strict convexity in $(v,y)$ on the curve and $F_\lambda>0$ exclude it except at the stated contact with $\lambda=\lambda_{\rm v}(\delta)$. The reverse follows by testing the same contact point for smaller $\lambda$ near $\lambda_0$, and directly from \eqref{lim} for limiting $\lambda<\lambda_0$.
\end{proof}

\subsection{A normalized inversion contour}\label{sec:inverse}
For $\delta$ small and $\lambda$ in a fixed compact range use the following normalization. For any $x\ge0$, $t>0$, choose $s>0$ with
\[
 t=xh'(s)+\frac1{2s}.
\]
The endpoint limits give existence. Uniqueness is unnecessary. Put $\Lambda=xh(s)$, so $st=\Lambda m+1/2$. Up to the positive factor $h(s)e^{st-\Lambda}/(2\pi)$ the inverse equals
\begin{equation}\label{I}
 \I=\Rr\int_{\mathcal C}
 \frac{H_u(1+w)}{1+w}
 \exp\{w/2-\Lambda\Psi_u(w)\}\,\frac{\dd w}{\ii}.
\end{equation}
Here $\mathcal C$ starts at zero, runs to $16\ii$ on the imaginary axis and continues along $w=-(y-16)/4+\ii y$, $y\ge16$. This follows from inversion at $s(1+w)$, using conjugate symmetry. For the small values of $\delta$ under consideration, $\pi/\alpha>2\pi/3$. The contour can therefore be bent as indicated, since the original time is positive and $h$ is sublinear in the sector. Equivalently deform the sector contour of Section~\ref{sec:kernel}. For $x>0$ the entire positive imaginary axis is also allowed by absolute decay.

\subsection{The limiting bilateral transform}\label{sec:bilateral}
Let $T>0$, $\lambda>0$. On the principal branch set $\Phi_\lambda(z)=-(1+z)\log z+\lambda z^2/4$ and put
\[
 W_{\lambda,T}(z)=e^{T\Phi_\lambda(z)}/z,\qquad
 p_{\lambda,T}(X)=\frac{1}{2\pi\ii}\int_{c-\ii\infty}^{c+\ii\infty}
 e^{Xz+T\Phi_\lambda(z)}\,\frac{\dd z}{z},
\]
where $c>0$ here denotes an arbitrary abscissa. The quadratic gives Gaussian decay on vertical lines, uniformly on compact parameter sets. Thus $p$ is real analytic in $(\lambda,T,X)$ and independent of the line. On moving the line to either side of any given abscissa one obtains absolute integrability of $e^{-sX}p(X)$ for every $s>0$, with the same conclusion for all spatial derivatives. Fourier inversion gives
\[
 \int_{\RR}e^{-sX}p_{\lambda,T}(X)\,\dd X=W_{\lambda,T}(s).
\]
Increasing $\lambda$ by $d>0$ convolves $p$ with a centered normal density of variance $Td/2$. Thus nonnegativity becomes strict under this increase.
\step{A necessary bound}
For fixed $s>0$ and $y>0$, taking the modulus of the transform at $s(1+\ii y)$ gives
\[
 -(1+T)L(y)+TsD(y)-T\lambda s^2y^2/4\le0
\]
whenever $p\ge0$. If this holds for arbitrarily large $T$, optimization over $s$ after division by $T$ gives $\lambda\ge\lambda_0$.

\begin{theorem}\label{sign}
The inequality $p_{\lambda,T}(X)\ge0$ holds for all $T>0$ and $X\in\RR$ if and only if $\lambda\ge\lambda_0$. In the whole of this range one has strict positivity. In particular,
\begin{equation}\label{eq:sign}
 \Rr\int_0^\infty e^{X(1+\ii y)+T\Phi_{\lambda_0}(1+\ii y)}
 \,\frac{\dd y}{1+\ii y}>0\qquad (X\in\RR,\ T>0).
\end{equation}
\end{theorem}
The integral is $\pi p_{\lambda_0,T}(X)$ by conjugate symmetry. The necessary bound and Gaussian convolution reduce the proof to \eqref{eq:sign}. We first control the parameters at infinity, which is also needed for the original kernel. Appendices~\ref{sec:mom} and~\ref{sec:contour} prove \eqref{eq:sign} for the remaining parameters independently of Theorem~\ref{lowermain}.

\subsection{Compactification and comparison of two Gaussian integrals}\label{sec:gaussian}
Write $z=1+w$, $B_0=w-\log z$ and $B_1=w-z\log z$. Define
\[
 P_q=B_0+qB_1+\lambda q^2w^2/4,\qquad
 J_\lambda(T,q)=\Rr\int_{\mathcal C} e^{w/2+TP_q(w)}\frac{\dd w}{\ii z}.
\]
For $T,q>0$ the change of variable $\zeta=qz$ yields
\begin{align}
 J_\lambda(T,q)&=\pi e^{-Xq-T\Phi_\lambda(q)}p_{\lambda,T}(X),\label{transform}\\
 X&=T(1/q+1+\log q-\lambda q/2)+1/(2q).\notag
\end{align}
For $\lambda\ge\lambda_0$ the map $q\mapsto X$ decreases strictly onto $\RR$, since $1-q+\lambda q^2/2>0$. Deforming the contour is justified by Gaussian decay in the sector of the bend.

Put $a=\sqrt T$, $b'=q\sqrt{\lambda T}/2$, $N=a^2+(b')^2$, $A=a/\sqrt N$, $B=b'/\sqrt N$ and $e=2/\sqrt\lambda$. Then
\[
 TP_q=NQ,\qquad Q=A^2 B_0+eAB B_1+B^2w^2.
\]
Here $A,B\ge0$, $A^2+B^2=1$ and $0\le e\le2/\sqrt{\lambda_0}$. The integral extends continuously to the endpoints of this arc and to $N=0$. Indeed on the bent tail $\Rr B_0\le-c_1 y$, $|B_1|\le C y\log y$, $\Rr w^2\le-c_1 y^2$ for large $y$. Absorbing the mixed term gives
\[
 \Rr Q\le-c_2(A^2 y+B^2y^2)
\]
there, with uniform positive constants. The factor $e^{w/2}$ now supplies domination for bounded $N$.

If $eAB=0$ or $N=0$, the integral is strictly positive. Up to a positive constant it is the bilateral inverse of $z^{-1-a^2}\exp((b')^2z^2)$ at $1/2+a^2-2(b')^2$. This is the convolution of $x_+^{a^2}/\Gamma(1+a^2)$ (the step function for $a=0$) with a Gaussian of variance $2(b')^2$. For $b'=0$ the evaluation point is positive.

\begin{lemma}\label{large}
For $\lambda\ge\lambda_0$ the normalized integral with phase $NQ$ is strictly positive for all sufficiently large $N$, uniformly in the compact parameters above. The same conclusion holds along any sequence of original kernels with $\delta\downarrow0$, $\lambda$ in a compact positive interval, \eqref{vertical} valid and $\Lambda\rho^2\to\infty$.
\end{lemma}
\begin{proof}
Use the vertical contour and take subsequences. For $Q$ we have
\[
 -\Rr Q(\ii y)= A^2L-eAB D+B^2 y^2\ge0 .
\]
The quadratic coefficient at zero is uniformly positive since $\lambda_0>1/2$. For $y$ large the loss is uniformly at least $c_3\log y$ by absorbing $eAB D$ into $B^2y^2/2+C A^2$. The vertical formula is valid also for $B=0$ by power decay for large $N$. For the original problem the phase per unit scale is $-\Psi_u/\rho^2$ at scale $\Lambda\rho^2$. The same tail conclusion holds by Lemma~\ref{tail}. For $u\to u_*>0$ its limit has strict loss except at zero. For $u\to0$ the limiting phases are positive multiples of $Q$, by \eqref{exp} and Section~\ref{sec:vertical}. In all cases convergence of the phases and their derivatives holds on compact frequency intervals.

The amplitudes on the vertical line are bounded and equal one at zero. For either scale $S\to\infty$, the central contribution equals
\[
 S^{-1/2}\big(\sqrt{\pi/(2k)}+o(1)\big)
\]
where $k>0$ is minus the second derivative of the limiting real phase in $y$ at zero. This follows by setting $y=v/\sqrt S$ and applying Gaussian domination. The linear term vanishes identically and the quadratic term is real. The tail above a sufficiently large fixed frequency is exponentially small by integration of $Cy^{-c_3 S}$. A strict limiting gap gives the same conclusion on compact intervals away from zero, except at the contact treated next.

\step{The only competing maximum}
A second zero of the limiting loss requires $\lambda\to\lambda_0$ and the limiting direction $q_0=2D(y_0)/(\lambda_0y_0^2)$. Rescale by $S=T$ in the canonical case and $S=\Lambda\lambda\delta^2/2$ in the original case. These are comparable to the respective previous scales in this direction. In the original problem $q=u/(\lambda\delta)\to q_0$. The limiting phase is $P_{q_0}$ at $\lambda_0$ and the limiting amplitude is $e^{\ii y/2}/(1+\ii y)$. Write
\[
 Z=1+\ii y_0,\qquad K=1-q_0+\lambda_0q_0^2/2,\qquad
 C=P_{q_0}''(\ii y_0)=Z^{-2}-q_0/Z+\lambda_0 q_0^2/2.
\]
The positive definite Hessian in Section~\ref{sec:vertical} gives $\Rr C>0$. Near $y_0$ let $y_n$ be the local maximum of the real part of the actual phase $F_n(y)$ per unit scale. Then $y_n\to y_0$, $\Rr F_n(y_n)\le0$ and $F_n'(y_n)$ is purely imaginary. Setting $y=y_n+v/\sqrt S$, removing the constant factor $e^{S F_n(y_n)}$ and the phase $e^{\ii\xi_n v}$, $\xi_n=\sqrt S\Imr F_n'(y_n)$, leaves convergence in $L^1(\RR)$ to
\[
 (e^{\ii y_0/2}/Z)\exp(-Cv^2/2)
\]
by strict local concavity and Taylor's formula, extending by zero outside the rescaled neighborhood. Hence even for unbounded $\xi_n$ the absolute contribution is at most
\[
 S^{-1/2}\left(\frac{\sqrt{2\pi}}{|Z|\sqrt{|C|}}+o(1)\right)
\]
by the Fourier transform of the complex Gaussian.

The central coefficient is $\sqrt{\pi/(2K)}$. To compare, set $L=L(y_0)$. From $H(y_0)=0$,
\[
 q_0=\frac{y_0^2}{(1+y_0^2)L},\qquad
 \lambda_0q_0^2=4L/y_0^2,\qquad \Rr(Z^2 C)=K-2L .
\]
As $y_0>4$, $2L-5K>11L/8-5+80/(17L)>0$ by the negative discriminant. Thus $|Z^2 C|>4K$, which is exactly the strict comparison needed.
\end{proof}

\subsection{Identification of the Cauchy threshold}\label{sec:return}

\begin{proof}[Completion of the proof of Theorem~\ref{lowermain}]
Work first on the vertical contact curve $\lambda=\lambda_{\rm v}(\delta)$ of Section~\ref{sec:vertical}. If there were nonpositive points along a sequence $\delta\downarrow0$, choose $u,\Lambda$ as in Section~\ref{sec:inverse}. The product $\Lambda\rho^2$ must remain bounded after extraction by Lemma~\ref{large}. Take subsequences throughout.

If $u\to u_*>0$, take $\Lambda\to\Lambda_*<\infty$. The limit of \eqref{I} is, up to a positive factor, the inverse at $\Lambda_*u_*/2+1/2$ of
\[
 \frac{\sqrt{1-u_*+u_*z}}{z}
 e^{-\Lambda_*\sqrt{1-u_*+u_*z}}.
\]
Indeed Lemma~\ref{tail} and the factor $e^{w/2}$ give domination on $\mathcal C$. The inverse is strictly positive. With $k=(1-u_*)/u_*$ the first factor is $\sqrt{u_*}(1+k/z)(z+k)^{-1/2}$ with strictly positive inverse on $(0,\infty)$. The second factor is the transform of a nonzero positive measure by Bernstein composition. Its support meets every neighborhood of zero by sublinear growth of its negative logarithm. Convolution gives the claim.

If $u\to0$, put $a^2=\Lambda\lambda\delta^2/2$ and $(b')^2=\Lambda u^2/8$. These quantities stay bounded. With $e=2/\sqrt\lambda$, \eqref{exp} gives
\[
 -\Lambda\Psi_u=a^2 B_0+eab' B_1+(b')^2w^2+o(1)
\]
locally uniformly, and $H_u(1+w)\to1$. Again dominated convergence follows by Lemma~\ref{tail}. If either limiting coefficient is zero, Section~\ref{sec:gaussian} gives a strictly positive limit. Otherwise $T=a^2$ and $q=u/(\lambda\delta)$ have strictly positive limits, and the limiting integral $J_{\lambda_0}$ is positive by \eqref{transform} and Theorem~\ref{sign}. This final contradiction proves positivity on the curve, strictly at every finite point for all sufficiently small $\delta>0$.

By \eqref{eq:stableavg} all smaller admissible orders on its ray have strictly positive kernel. No larger order can satisfy \eqref{vertical}, since scaling it down would make the vertical inequality strict at the nonzero contact. Thus the threshold is $A(r)=1+\delta$ with
\[
 r=\frac{\delta^2\lambda_{\rm v}(\delta)}{1+\delta}.
\]
The analytic map $\delta\mapsto\delta\sqrt{\lambda_{\rm v}(\delta)/(1+\delta)}$ has positive derivative $\sqrt{\lambda_0}$ at zero and therefore admits a local analytic inverse.

\step{Exact second coefficient}
Put $w_0=\ii y_0$, $z_0=1+w_0$, $\ell_0=\log z_0$ and $v_0=2D(y_0)/y_0^2$. With $u=\delta v$,
\[
 H_u(z)^2=(1-\delta v)z^{\lambda\delta^2}+\delta v z^{1+\delta}.
\]
At fixed $\lambda,v,z$, expanding this identity through degree three and taking the square root gives the coefficient of $\delta^3$ in $H_u(z)$ as
\[
 \frac{vz(\log z)^2}{4}-\frac{v\lambda\log z}{2}
 -\frac{v(z-1)(\lambda+vz)\log z}{4}+\frac{v^3(z-1)^3}{16}.
\]
The last term at $z_0$ is purely imaginary. Differentiate the contact equation of Section~\ref{sec:vertical} and use $F_v=F_y=0$ there to obtain
\begin{equation}\label{eq:l1}
 \lambda_1=\lambda_{\rm v}'(0)
 =-\frac{2}{L(y_0)}\Rr\left[
 \frac{v_0z_0\ell_0^2}{4}-\frac{v_0\lambda_0\ell_0}{2}
 -\frac{v_0w_0(\lambda_0+v_0z_0)\ell_0}{4}\right].
\end{equation}
Inverting $r=\lambda_0\delta^2+(\lambda_1-\lambda_0)\delta^3+O(\delta^4)$ gives \eqref{eq:small}.
\end{proof}

\subsection{The direction in which nonpositive points escape}\label{sec:escape}
Write $C_*=\lambda_0^{-1/2}$ and $C_2=(\lambda_0-\lambda_1)/(2\lambda_0^2)$.
Taking $A(0)=1$, the analytic expansion also gives
\[
 A'(r)=\frac{C_*}{2\sqrt r}+C_2+O(\sqrt r),\qquad
 A''(r)\sim-\frac{C_*}{4r^{3/2}}.
\]
Thus the boundary is strictly concave for small positive $r$. There is a precise spatial consequence of the nonzero contact.

\begin{corollary}\label{cor:escape}
Fix $r>0$ sufficiently small. Put $a_*=A(r)$, $\delta_*=a_*-1$, $d_*=a_*(1-r)$, $u_*=\delta_*v(\delta_*)$ and $s_*=(u_*/(1-u_*))^{1/d_*}$. Let $h_*(s)=\sqrt{s^{a_*}+s^{ra_*}}$. If $a_n\downarrow a_*$ and $G_{a_n,ra_n,c}(x_n,t_n)\le0$, then
\[
 |x_n|,t_n\longrightarrow\infty,\qquad
 \frac{t_n}{|x_n|}\longrightarrow
 c^{(a_*/2-1)/d_*} h_*'(s_*).
\]
This limiting ratio tends to $1/(2\sqrt c)$ as $r\downarrow0$.
\end{corollary}
\begin{proof}
It suffices to work at $c=1$. By Lemma~\ref{lem:cone} the points stay inside a common cone and away from $t=0$. A bounded subsequence would give a finite contact by continuity, contrary to Theorem~\ref{lowermain}. Thus both coordinates tend to infinity in absolute value. After extraction let $t_n/|x_n|\to v>0$ and choose $s_n$ with $h_n'(s_n)=t_n/|x_n|$, where $h_n$ denotes the symbol for $(a_n,ra_n)$. By the endpoint behavior of $h_n'$ the $s_n$ lie in a compact subinterval of $(0,\infty)$. Pass to a subsequence with $s_n\to s$.

If $s\ne s_*$, Proposition~\ref{prop:contactsmall} gives strict vertical loss at all nonzero frequencies on this line, and \eqref{curv} gives $h_*''(s)<0$. The estimates in the proof of Lemma~\ref{lem:cone} are uniform on nearby lines for nearby orders. Thus \eqref{saddle} gives strict positivity since $|x_n|h_n(s_n)\to\infty$. This contradiction forces $s=s_*$, hence $v=h_*'(s_*)$. Finally $s_*\sim u_*\sim v_0\delta_*$ because $(d_*-1)\log u_*\to0$, and $h_*(s_*)\to1$. Since $s_*h_*'(s_*)/h_*(s_*)=(ra_*+d_*u_*)/2$, the limiting slope tends to $1/2$ for $c=1$. The dilation in Section~\ref{sec:kernel} supplies the factor for general $c$.
\end{proof}

The two local descriptions leave a question about intermediate ratios. Can a finite contact and a vertical contact occur at the same critical pair? The compactness in Lemma~\ref{lem:cone} is local to strict vertical inequalities, so it does not settle this question. A related issue is whether $A$ is differentiable throughout $(0,1/2)$.

\appendix

\section{Restrictions on a last zero of the bilateral inverse}\label{sec:mom}

We now prove the sign assertion \eqref{eq:sign}. The proof uses only the scalar transform of Section~\ref{sec:bilateral} and the preceding estimates through Lemma~\ref{large}. For fixed $\lambda$ we first choose the largest time at which a nonpositive value occurs, if such a time exists. At that time a spatial zero is a minimum, whereas the time derivative is constrained only from the right.

For every fixed $\lambda\ge\lambda_0$ the set of $(T,X)$ with $T>0$ and $p_{\lambda,T}(X)\le0$ is compact in $(0,\infty)\times\RR$. Indeed Section~\ref{sec:gaussian} bounds $N$ by Lemma~\ref{large} and excludes limits with $N=0$ or $AB=0$. The change of variables \eqref{transform} then gives the claim. The same proof excludes nonpositive points for all sufficiently large $\lambda$. Otherwise $e\to0$, which was also a strictly positive limiting case.

\begin{lemma}\label{last}
If the nonpositive set is nonempty, its largest time $T_*$ exceeds one. At this time the kernel is nonnegative with a zero. More generally, at any zero of a globally nonnegative spatial profile,
\[
 \partial_{XX}p_{\lambda,T}(X)>0,\qquad
 \partial_\lambda p_{\lambda,T}(X)>0 .
\]
\end{lemma}
\begin{proof}
Nonnegativity at $T_*$ follows from continuity and maximality. At a zero of a nonnegative profile write $g=p_{\lambda,T}$, $g(X)=g'(X)=0$, and put
\[
 I_j=\int_0^\infty g(X-u)u^{-j}\,\dd u,\qquad j=0,1,2.
\]
All are finite by the double vanishing and left exponential decay. Let $D_X$ denote differentiation in $X$ and interpret its functions as multipliers in the bilateral Laplace transform. The multiplier $\log z$ has the representation
\[
 (\log D_X)g(X)=\int_0^\infty
 \frac{e^{-u}g(X)-g(X-u)}{u}\,\dd u.
\]
This follows from the scalar Frullani identity on the vertical line. Gaussian decay permits inversion, using the first-order cancellation at zero. At our point this gives $-I_1$, and for $g'$ it gives $I_2$ by integration by parts. Differentiating $W$ with respect to $z$ and inverting its negative derivative gives
\[
 Xg(X)=(1+T)\int_{-\infty}^X g(v)\,\dd v
  +T(1+\log D_X)g(X)-\frac{T\lambda}{2}g'(X).
\]

Evaluating this identity and its derivative at the zero gives
\[
 I_1=(1+1/T)I_0,\qquad \frac{\lambda}2 g''(X)=I_2>0.
\]
The heat equation in $\lambda$ gives $\partial_\lambda p=Tg''/4>0$. Moreover $\partial_T p=\Phi_\lambda(D_X)g$ gives at the same point
\[
 \partial_T p=I_1-I_2+\lambda g''/4=I_1-I_2/2 .
\]
At the last zero this derivative is nonnegative by the right-hand sign. Strict Cauchy--Schwarz for $g(X-u)\,\dd u$ yields
\[
 1+1/T_*=I_1/I_0<I_2/I_1\le2.
\]
Strictness holds since the nonzero analytic profile has support containing an interval. This proves the lemma.
\end{proof}

\subsection{Two moment identities}\label{sec:moments}
Suppose the conclusion of Theorem~\ref{sign} fails. By Lemma~\ref{last} choose a last zero for $\lambda=\lambda_0$. Throughout the rest of the appendices put
\[
 a=\lambda_0/2,\quad \sigma=1/T,\quad x=X/T,\quad
 h=(1+\sigma)^{-1},\quad F(z)=\Phi_{\lambda_0}(z)+xz .
\]
In the appendices $r$ denotes the unique positive real saddle of $F$. Thus
\[
 x=x(r)=1+1/r+\log r-ar,\qquad K=1-r+ar^2,\quad x'(r)=-K/r^2.
\]
Here $K>0$. We use $.33802<a<.33804$. To see this, $H(6.26)\in(.0004,.0006)$ and $H(6.27)\in(-.0026,-.0022)$ in Section~\ref{sec:vertical}. On this interval $H'<0$, and $|f'|=|fyH/((1+y^2)LD)|<.0001$, while $.676058<f(6.26)<.676061$. These bounds imply the claimed enclosure.

Use the notation of Lemma~\ref{last} at a last zero with $T=T_*$. Let $U$ have law $g(X-u)\,\dd u/(u I_1)$ on $(0,\infty)$ and $V=U/h$. Then
\[
 \EE U=h,\qquad \EE V=1,\qquad \EE V^{-1}\le 2h .
\]
We claim that
\begin{equation}\label{momentid}
 a\EE U^{-1}=(2-h)\EE V^2-(1-h)-2\EE[(V-1)\log V].
\end{equation}
To verify it, write $M_j=\int_0^\infty u^j g(X-u)\,\dd u$ for $\Rr j>-3$, and let $\psi$ be the logarithmic derivative of $\Gamma$. For $j>-1$ one has
\[
 \int_0^\infty u^j(\log D_X)g(X-u)\,\dd u
 =\psi(1+j)M_j-M_j'.
\]
Indeed the corresponding integral for $D_X^{-b}$, $b>0$, is $\Gamma(1+j)M_{j+b}/\Gamma(1+j+b)$ by the beta integral. Differentiate at $b=0$ with a minus sign. Vertical inversion gives exponential domination in $u$ for the differentiated multipliers on a fixed positive line. Integrating the identity for $Xg$ from Appendix~\ref{sec:mom} at $X-u$ gives
\begin{align*}
 \frac XT M_j={}&\left(\sigma+\frac{1+\sigma}{j+1}\right)M_{j+1}
 +(1+\psi(1+j))M_j-M_j' -\frac{\lambda_0}2 j M_{j-1}.
\end{align*}
At $j=0$ and in the limit $j\downarrow-1$, respectively, this yields
\begin{align*}
 X/T&=1-\gamma+(1+2\sigma)\EE U^2/h-\EE[U\log U]/h,\\
 X/T&=1-\gamma+\sigma h+\EE[U\log U]/h-2\EE\log U+a\EE U^{-1}.
\end{align*}
Here $\gamma$ is Euler's constant. The poles cancel since $(1+\sigma)M_0=M_{-1}$. The factor two arises from both $\psi(1+j)M_j$ and $-M_j'$. Subtraction proves \eqref{momentid}.

The factor $\EE U^{-1}=I_2/I_1$ on the left of \eqref{momentid} is at most two. A last zero gives a one-sided time derivative inequality, so replacing it by two gives an upper bound only.

\step{An upper bound for the reciprocal time}
Let $dv^3-Bv^2-Av-C$ be the cubic Hermite interpolant of $2v(v-1)\log v$ at $2/5$ and $29/20$, using values and first derivatives. The interpolation remainder, or four applications of Rolle's theorem, gives for $v>0$
\[
 d v^2-2(v-1)\log v\ge A+Bv+C/v.
\]
Indeed the fourth derivative of the difference after multiplication by $v$ is $4/v^2+4/v^3$. The four interpolation equations give
\[
 1.2631<d<1.2632,\quad A>-.1662,\quad B>2.0073,\quad -.6138<C<0.
\]
If $\sigma\ge .37$, then $h\le 100/137$ and $2-h-d\ge 174/137-d>0$. Taking expectations in the interpolation bound and using \eqref{momentid}, $\EE V=1$, $\EE V^2\ge1$ and $\EE V^{-1}\le 2h$, we obtain
\begin{align*}
 2a &\ge (2-h-d)\EE V^2-(1-h)+A+B+C\EE V^{-1}\\
 &\ge A+B+1-d+2hC\\
 &>-.1662+2.0073+1-1.2632-\frac{200}{137}\cdot .6138>.6818.
\end{align*}
This contradicts $2a<.67608$. Thus $\sigma<.37$.

Next use $j=1$ in the formula for $M_j$. Put $b=M_2/M_1$. Jensen's inequality gives $M_1'/M_1\le\log b$, and $M_1/M_0\ge M_0/M_{-1}=h$. Minimizing $(1+3\sigma)b/2-\log b$ yields
\begin{equation}\label{clock}
 x\ge 3-\gamma+\log((1+3\sigma)/2)-a(1+\sigma).
\end{equation}
The right side is strictly increasing for $0\le\sigma\le.37$.

In particular, the last zero must have $T>100/37$. The next appendix shows that the inverse is positive at every point satisfying these two restrictions. This will exclude the last zero for the full range of parameters.

\section{Contour estimates at the critical parameter}\label{sec:contour}

We retain the notation of Section~\ref{sec:moments}. Throughout this appendix assume $0<\sigma<.37$ and \eqref{clock}. Terminating decimals in inequalities denote exact rational numbers. The estimates below use bounds on elementary functions and polynomials. Section~\ref{sec:numbers} gives the error bounds used in the scalar comparisons.
For a contour from $r$ into the upper half-plane ending at infinity in the sector $\pi/4<\arg z<3\pi/4$, put
\[
 n=TK,\qquad
 I=\sqrt n\,\Rr\int e^{T(F(z)-F(r))}\,\frac{\dd z}{\ii z}.
\]
By symmetry and contour deformation $I=\pi\sqrt n\,e^{-TF(r)}p_{\lambda_0,T}(X)$. A contact with the negative real axis uses the upper boundary value, justified by a limit from above. Quadratic decay justifies the deformation at infinity. We will prove $I>0$ at every candidate for a last zero.

For large $r$ the level curve $\Imr F=0$ leads directly to infinity. For smaller $r$ we take a contour through $-1$. We give a lower bound for the integral up to $-1$ and an upper bound for the absolute value of the rest. The most sensitive range is treated in Section~\ref{sec:middle}. There the outgoing ray crosses the vertical line through $r$ at its own maximum of $\Rr F$. This choice allows us to use the exact definition of $\lambda_0$ even when the real parts agree at two distinct frequencies.

\subsection{Arcs of constant phase}\label{sec:arc}
Write $z=R e^{\ii\theta}$, $0<\theta<\pi$, and set
\[
 H_*(R,\theta)=\frac{\theta}{R\sin\theta}+\log R+\theta\cot\theta-aR\cos\theta .
\]
Then $\Imr F=R\sin\theta(x-H_*)$. On a curve $H_*=x$ the real integral defining $I$ has positive integrand in $\dd\theta$, since $\Rr(\dd z/(\ii z))=\dd\theta$.

\step{The range $r\ge1.6$}
Here $x\le x(1.6)<1.555$. For $0\le\theta\le.86$ the function $H_*$ is strictly decreasing in $R$ by $4a\theta\cot\theta>1$. For $.86\le\theta<\pi/2$ take $R_b=1/(2a\cos\theta)$. On $R>R_b$ it is again strictly decreasing, and
\[
 H_*(R_b,\theta)=(1+2a)\theta\cot\theta-\log(2a\cos\theta)-1/2>1.558 .
\]
At $\theta=.86$ the value exceeds $1.559$ and the expression increases. Indeed the derivative has the sign of
$\sin\theta\cos\theta+\sin^3\theta/((1+2a)\cos\theta)-\theta$, positive at $.86$ and increasing since its derivative is $\sin^2\theta((3+\tan^2\theta)/(1+2a)-2)$. The root continues from $r$ to infinity as $\theta\uparrow\pi/2$. This proves strict positivity in this range. For convergence at the end one can truncate at circles and use Gaussian decay.

\step{The range $.9\le r\le1.6$}
Here $x>1.554$. For $1.2\le\theta<\pi$ there is a unique root in $0<R<1.5$, tending to one at $\pi$. Indeed $R^2\partial_R H_*=-\theta/\sin\theta+R-aR^2\cos\theta$ is negative up to $1.5$. For $\theta\le\pi/2$ its maximum there is attained at $1.5$, and $\theta/\sin\theta+2.25a\cos\theta>1.5$. For $\theta\ge\pi/2$ the same inequality follows by differentiation.

On $[1.2,\pi/2]$ this bound follows from convexity of $\theta/\sin\theta$ as a function of $v=1-\cos\theta$ and the tangent at $\theta=1.2$. Indeed the slope of the tangent is $(\sin\theta-\theta\cos\theta)/\sin^3\theta$ at $1.2$. It is less than $2.25a$, and the tangent has value greater than $1.509$ at $v=1$. On $[\pi/2,\pi)$ the slope of $\theta/\sin\theta$ in $v$ is at least one. We also need $H_*(1.5,\theta)\le H_*(1.5,1.2)<1.55$. For this, multiply $\partial_\theta H_*(1.5,\theta)$ by $\sin^2\theta$ and call the result $Q$. Its derivative is
\[
 Q'=\sin^2\theta\left(\frac{2\theta}{3\sin\theta}-2+4.5a\cos\theta\right).
\]
The expression in parentheses is convex in $v$, negative at $1.2$ and tends to infinity. Convexity follows from
\[
 \frac{\theta}{\sin\theta}=\sum_{j\ge0}
 \frac{4^j(j!)^2}{(2j+1)!}(v/2)^j,
\]
obtained by differentiation or the beta integral. Thus $Q$ has its maximum at an endpoint and both endpoint values are negative.

At $\theta=1.2$ the small root $R_*$ satisfies $.82r<R_*<r$. To verify this, $r(H_*(ur,\theta)-x)$ equals
\[
 \frac{\theta}{u\sin\theta}-1+r(\log u+\theta\cot\theta-1)
 +ar^2(1-u\cos\theta).
\]
At $u=.82$ its minimum is positive, and at $u=1$ both endpoint values in $r$ are negative. For $r>1.5$ the derivative in $R$ is still negative through $1.6$ at $\theta=1.2$. The root tends to $1$ at $\pi$ by multiplying its equation by $R\sin\theta$.

For $.9\le r\le1.6$ the contour will follow the circle to angle $1.2$, the radial segment to $R_*$ and this positive arc to $-1$. For $r\le.9$ we use the entire upper semicircle and then the segment from $-r$ to $-1$. Each contour continues on a ray from $-1$ as described in Section~\ref{sec:ray}.

\subsection{The integral up to the negative real axis}\label{sec:circle}
Let $I_0$ be the contribution up to $-1$, with the normalization $\sqrt n$ introduced above. On the circle $z=r e^{\ii\theta}$ put $u=1-\cos\theta$ and write $F(r)-F(z)=D_c+\ii B_c$. Directly
\begin{align*}
 D_c&=K u+r(2u-\theta\sin\theta)-ar^2 u^2,\\
 B_c&=\theta-\sin\theta-r(\sin\theta-\theta\cos\theta)+ar^2 u\sin\theta.
\end{align*}
The integrand is $e^{-TD_c}\cos(TB_c)\,\dd\theta$. For $r\le.9$ the segment from $-r$ to $-1$ costs less than $.003$ after normalization. Indeed $F(r)-\Rr F(-r)=2(1+r-ar^2)\ge2$, and
$\partial_v\Rr F(-v)=1-1/v+\log v+av-x\le-1/v$ for $r\le v\le1$. Integrating gives $\sqrt n e^{-2T}/T<.003$.

\step{The range $.30\le r\le.90$}
Use constants $c,d,b$ with
\[
 cK\theta^2/2\le D_c\le K(\theta^2/2+d\theta^4),
 \qquad |B_c|\le b\theta^3 .
\]
The angular estimates in Table~\ref{tab:central} are proved in Section~\ref{sec:angle}. $S$ is an upper bound on $\sigma$ from \eqref{clock} and $\sigma<.37$. The last column is a strict lower bound.
\begin{center}\begin{minipage}{\linewidth}\centering
\small\refstepcounter{table}\label{tab:central}\textbf{Table~\thetable.} Bounds on the semicircle and lower bounds for $I_0$.\par\smallskip
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{cccccc}\hline
$r$ & $S$ & $c$ & $d$ & $b$ & $I_0$\\\hline
$[.30,.37]$&.37&.700&0&.082&.98\\
$[.37,.45]$&.37&.789&0&.067&1.09\\
$[.45,.50]$&.37&.900&.001&.056&1.16\\
$[.50,.55]$&.37&.979&.005&.051&1.17\\
$[.55,.60]$&.37&.985&.0095&.046&1.165\\
$[.60,.65]$&.32&.987&.014&.041&1.165\\
$[.65,.70]$&.27&.984&.019&.036&1.165\\
$[.70,.80]$&.23&.967&.029&.031&1.15\\
$[.80,.90]$&.18&.930&.040&.021&1.15\\\hline
\end{tabular}
\end{minipage}\end{center}

Indeed $e^{-v}\ge1-v$ and $1-\cos v\le v^2/2$ give the lower bound
\begin{equation}\label{central}
 \sqrt{\frac\pi2}\left(1-\frac{3d}n-
 \frac{15b^2\sigma}{2K^3c^{7/2}}\right)
 -\frac{e^{-\pi^2 n/2}}{\pi\sqrt n}-.003 .
\end{equation}
Here the two errors under the integral are $nd\theta^4 e^{-n\theta^2/2}$ and $T^2 b^2\theta^6 e^{-cn\theta^2/2}/2$, integrated up to infinity. Use $K\ge1-r_++ .338r_+^2$ at the right endpoint $r_+$ of each row.

\step{The range $r\le.30$}
Here $D_c\ge Ku$ everywhere, since $2u-\theta\sin\theta\ge u^2/3$ by the series for $\theta/\sin\theta$ in Section~\ref{sec:arc}, multiplying by $1+\cos\theta$. Up to $\pi/2$, $D_c\le K\theta^2/2$ by
$2u-\theta\sin\theta\le\theta^4/12$ and $\theta^2/2-u\ge .038\theta^4$ from Taylor's formula. Also $0\le B_c\le\theta^3/6$ there. Indeed $\sin\theta-\theta\cos\theta=\int_0^\theta t\sin t\,\dd t$ lies between $\theta^2\sin\theta/3$ and $\theta^3/3$ and $\theta-\sin\theta\ge .14\theta^3$. Apply the same estimate as \eqref{central} with $c=.8$, $d=0$, $b=1/6$, cutting the Gaussian at $\pi/2$ instead of $\pi$ and subtracting $(\pi/2)\sqrt n e^{-n}$ for the remaining arc. Since $K\ge .7304$ and $n>1.97$ this gives $I_0>.35$.

\step{The range $.9\le r\le1.6$}
On $0\le\theta\le1.2$, Section~\ref{sec:angle} gives
\[
 .17K\theta^2\le D_c\le K\theta^2/2,\qquad
 |B_c|\le.12K\theta^2.
\]
On the connecting radial segment the loss is at least $b_0K$ where $b_0=.44$ up to $r=1.4$ and $b_0=.25$ thereafter.

For the radial estimate let $t=1.2$ and $z=vre^{\ii t}$, $.82\le v\le1$. As a function of $R=vr$, the second derivative of $\Rr F$ is
$1/R^2-\cos(t)/R+a\cos(2t)$, strictly decreasing on the segment. The first derivative at $R=r$ is positive, since
\[
 -1+(1+\cos t)\frac{t r}{\sin t}-ar^2(1+2\cos t)>0
\]
at both endpoints in $r$ and is concave. Thus the maximum is at an endpoint in $v$. At $v=.82,1$ the required bound follows by subtracting $b_0K$ from
\[
 \log v+1+r-ar^2/2
 -vr\big[(1+1/r-ar-\log v)\cos t+t\sin t\big]
 -\tfrac a2 v^2r^2\cos(2t).
\]
These quadratics are positive on the respective intervals, as is seen at the endpoints and any interior minimum.

Put $w=\sqrt n\theta$ and $w_*=\sqrt{\pi/.24}$. For $w\le w_*$ the cosine is nonnegative. A lower bound for the rescaled integrand is $e^{-w^2/2}(1-.12^2w^4/2)$. Beyond $w_*$ use $-e^{-.17w^2}$. Set $b=1.2\sqrt n$. The radial cost is bounded by $.199\sqrt n e^{-b_0 n}$ because $\log(1/.82)<.199$. The other arc is positive. It follows that
\[
 I_0\ge\sqrt{\pi/2}(1-.0216)-.199\sqrt n e^{-b_0 n}
 -\begin{cases}
 e^{-b^2/2}/b,& b\le w_*,\\
 e^{-w_*^2/2}/w_*+e^{-.17w_*^2}/(.34w_*),& b>w_*.
 \end{cases}
\]
In the first range $n\ge2.3$ for $r\le1.4$ and $n\ge3.2$ for $r\ge1.4$ by \eqref{clock}. For instance use the subintervals with endpoints $.9,.97,1.1,1.3,1.4,1.6$, bounding $\sigma$ on them by $.146,.131,.109,.088,.081$, respectively. In the other range $n>9$. In each case the displayed lower bound is greater than one. For example, when $b\le w_*$ both costs decrease with $n$ on the specified range, so one can use $n=2.3$ or $3.2$, respectively. When $b>w_*$ use $n=9$ for the radial term with $b_0=.25$.

\subsection{Polynomial bounds on the circular arcs}\label{sec:angle}
We give details to make the bounds in Section~\ref{sec:circle} checkable by rational arithmetic. For an interval $[l,u]$ of radii, it suffices to check the three quadratic Bernstein coefficients in $r$ and the two endpoints in $a$. That is, evaluate the linear expressions in $1,r,r^2$ with $(r,r^2)$ replaced by
\[
 (l,l^2),\quad ((l+u)/2,lu),\quad (u,u^2).
\]
This works because the weights $(1-s)^2,2s(1-s),s^2$ sum to one for $s=(r-l)/(u-l)$. Use the same replacement in $K$.

The Taylor coefficients of $D_c$ and $B_c$ in degrees $2j$ and $2j+1$ are respectively
\begin{align*}
 d_j&=\frac{(-1)^{j+1}}{(2j)!}\left[1-(2j-1)r+(2^{2j-1}-1)ar^2\right],\\
 b_j&=\frac{(-1)^{j+1}}{(2j+1)!}\left[1-2jr+(2^{2j}-1)ar^2\right].
\end{align*}
For $.3\le r\le.9$ take $N=9$, $M=10$. For $.9\le r\le1.6$ take $N=5$, $M=1.44$. The sums through $j=N$ bound the functions above, and those through $N-1$ below. Indeed from $j=N$ on, the brackets are positive and grow by a factor less than six at each step, while $\theta^2\le M$. For instance both brackets have the form $P_m=1-mr+(2^m-1)ar^2$ for $m=2j-1,2j$. We have
\[
 6P_m-P_{m+2}=5-(5m-2)r+(2^{m+1}-5)ar^2.
\]
Both $P_m$ and this difference are positive for $m\ge17$ if $ar\ge.338\cdot.3$, and for $m\ge9$ if $ar\ge.338\cdot.9$. The ratio of successive term moduli is thus bounded by $6M/((2N+1)(2N+2))<1$.

For a polynomial $P(z)=\sum_{i=0}^m c_i z^i$ on $[0,1]$, the bounds used below are the least and greatest of the $m+1$ numbers
\begin{equation}\label{ber}
 \mathcal B_j(P)=\sum_{i=0}^j c_i\frac{\binom ji}{\binom mi},
 \qquad 0\le j\le m.
\end{equation}
This follows by expanding $P$ in the basis $\binom mj z^j(1-z)^{m-j}$.

Specifically, the $c,d,b$ columns of Section~\ref{sec:circle} bound from below, above, and in absolute value, respectively, the coefficients \eqref{ber} of
\[
 \frac{2}{K}\sum_{i=1}^{8}d_i(10z)^{i-1},
 \qquad \frac1K\sum_{i=2}^{9}d_i(10z)^{i-2},
 \qquad \sum_{i=1}^{k}b_i(10z)^{i-1}\quad(k=8,9).
\]
Use the actual degree $m=7,7,k-1$, respectively. To illustrate the arithmetic, on $[.55,.60]$ the three bounds before relaxing to the displayed columns are $>.9855$, $<.00945$ and $<.04595$. The ratios of binomial coefficients can be generated starting with $1$ and multiplying successively by $(j-i)/(m-i)$ after index $i$.

In the range $.9\le r\le1.6$ take the least coefficient of the first polynomial and greatest of the second with $10$ replaced by $1.44$ and upper indices $4,5$ instead of $8,9$. For the phase take the absolute coefficients of
\[
 \frac1K\sum_{i=1}^{k}b_i(1.2z)^{2i-1},\qquad k=4,5,
\]
both expressed in degree nine. Thus the variable in the last polynomial is $\theta/1.2$. Table~\ref{tab:arc} records the resulting bounds.
\begin{center}\begin{minipage}{\linewidth}\centering
\small\refstepcounter{table}\label{tab:arc}\textbf{Table~\thetable.} Angular estimates for $0\le\theta\le1.2$.\par\smallskip
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{cccc}\hline
$r$ & $2D_c/(K\theta^2)$ lower & $(D_c/K-\theta^2/2)/\theta^4$ upper & $|B_c|/(K\theta^2)$ upper\\\hline
$[.9,1.2]$&.83&0&.097\\
$[1.2,1.4]$&.61&0&.108\\
$[1.4,1.5]$&.48&0&.093\\
$[1.5,1.6]$&.35&0&.119\\\hline
\end{tabular}
\end{minipage}\end{center}
All divisions by $K$ here mean division by the corresponding positive coefficient of $K$ after the substitution in $r$. Equivalently clear $K$ in the desired inequality first. This explains the bounds $.17$ and $.12$ used on the shorter arc.

\subsection{An estimate for the outgoing ray}\label{sec:ray}
Take $z=-1+(p+\ii)y$, $0\le y<\infty$, $0\le p<1$. Put
\[
 R(y)=\Rr F(z)-F(r),\qquad R_\sigma(y)=R(y)-\sigma\log|z|.
\]
The normalized ray contribution has modulus at most
$\sqrt{n(1+p^2)}\int_0^\infty e^{TR_\sigma(y)}\dd y$.
The following estimate captures the effect of the decreasing curvature without sacrificing the Gaussian constant at the maximum.

\begin{lemma}\label{ray}
Let $Y>0$, $R'(Y)=0$, $Z=-1+(p+\ii)Y$, $\Delta=-R(Y)\ge0$ and $\eta=\Rr((p+\ii)/Z)\ge0$. Suppose
\[
 -R_\sigma''(y)\ge B+C\min(1,Y/y),\qquad B>0,\quad C\ge0.
\]
Put $H=B+C$, $d=C/(3YH)$, $D=|Z|/\sqrt{K(1+p^2)}$. If $0<\sigma\le S$, the absolute contribution is at most
\begin{equation}\label{raybound}
 \frac{\sqrt{2\pi/H}}D e^{-\Delta/S}
 \left[ e^{S\eta^2/(2H)}
 + d\sqrt{\frac{S}{2\pi H}}+\frac{3d^2 S}{16H}\right].
\end{equation}
\end{lemma}
\begin{proof}
For $u=y-Y$ Taylor's formula gives a majorant
\[
 R_\sigma(Y+u)\le-\Delta-\sigma\log|Z|-\sigma\eta u
 -\frac H2\begin{cases}u^2,&u\le0,\\ u^2/(1+du),&u>0.\end{cases}
\]
For the right side, average $1/(1+tu/Y)$ with density $2(1-t)$ on $[0,1]$ and apply Jensen, using mean $1/3$. A second application with weights $B/H,C/H$ gives $1/(1+du)$.

On the positive half-line put $v=u/\sqrt{1+du}$. Then
\[
 u=v\sqrt{1+d^2v^2/4}+dv^2/2\ge v,
 \qquad \frac{\dd u}{\dd v}\le1+dv+3d^2v^2/8.
\]
On the left extend to $-\infty$ and use $v=u$. Keeping $e^{-\eta v}$ in the leading Gaussian integral and bounding it by one in the two positive half-line errors gives \eqref{raybound} first with $\sigma$ in place of $S$. Each factor increases with $\sigma$.
\end{proof}

\step{A uniform curvature test}
For $.34\le p\le .82$ and $S\le.37$, or $p=.89$ and $S\le.146$, put $B=.338(1-p^2)$. If $pY\ge1$, one may use any nonnegative $C$ bounded by
\begin{equation}\label{raycurv}
 \min\left\{2(1-p^2),\ \frac pY
 \left[1-\frac{S}{pY}-.09(1+2S)p^2\right]\right\}.
\end{equation}
To prove this, write $w=1/y$, $b=p-w$. Differentiation gives
\begin{align*}
 -R_\sigma''={}&a(1-p^2)+pw-\sigma w^2
 -(1+2\sigma)\frac{bw^3}{1+b^2}
 +(1+\sigma)\frac{(1-b^2)w^4}{(1+b^2)^2}.
\end{align*}
For $w\le p$, set $v=w/p$. The last two terms together are at least $-.09(1+2\sigma)p^3 w$. For $v\le1/3$ use $v^2(1-v)\le2/27$. Otherwise $b\le2p/3$ and
\[
 \frac{1+\sigma}{1+2\sigma}\frac{1-b^2}{(1+b^2)^2}\ge .30
\]
in both parameter ranges. Now $v^2(1-1.30v)\le4/(27\cdot1.30^2)<.09$.
For $w\le1/Y$ the desired bound follows directly. Between $1/Y$ and $p$ the lower bound $pw[1-.09(1+2S)p^2]-Sw^2$ increases since $1-.09(1+2S)p^2-2S>0$.

For $w\ge p$ put $q=w-p$. After subtracting $a(1-p^2)$ and multiplying by $(1+q^2)^2$, the coefficients in orders zero through four are
\begin{align*}
 &(1-\sigma)p^2+(1+\sigma)p^4,\\
 &(1-2\sigma)p+(5+6\sigma)p^3,\\
 &(11+10\sigma)p^2-(1+\sigma)p^4-\sigma,\\
 &(3+2\sigma)p(3-p^2),\qquad (2+\sigma)(1-p^2).
\end{align*}
They dominate the corresponding coefficients of $C(1+q^2)^2$. Indeed $C\le(1-S)p^2$ from the preceding monotonicity, and the quadratic coefficient is at least $2p^2$ since $p\ge.34$. This proves the test. In particular $R$ itself is strictly concave on every such ray. For this last conclusion the estimates for $w\le p$ and the polynomial for $w\ge p$ apply directly at $\sigma=0$, independently of $Y$.

\subsection{A ray with its maximum on the vertical line}\label{sec:middle}
For $.37\le r\le.90$ the important choice is a ray crossing the vertical line through the real saddle at the maximum of the real part on the ray. Set
\begin{align*}
 G(r,Y)&=1/r-r/(r^2+Y^2)-(1+r)L(Y/r)\\
 &\hspace{20mm}+Y\arctan(Y/r)-aY^2,\qquad p=(1+r)/Y .
\end{align*}
Choose the root $G=0$ in $[2.31,3.95]$. Then $Z=r+\ii Y$ and $YR'(Y)=G(r,Y)=0$, where $p$ is held fixed in the derivative. In particular
\[
 \Delta=(1+r)L(Y/r)-Y\arctan(Y/r)+aY^2/2\ge0
\]
by the defining maximum for $\lambda_0$ applied at $Y/r$. This removes the need to estimate a small difference near the point of equality.

The two partial derivatives are
\begin{align*}
 G_r&=-(1-r)/r^2-r/(r^2+Y^2)
 -(Y^2-r^2)/(r^2+Y^2)^2-L(Y/r),\\
 G_Y&=2rY/(r^2+Y^2)^2-Y/(r^2+Y^2)+\arctan(Y/r)-2aY.
\end{align*}
Both are negative on the stated rectangle. The endpoint brackets below give existence and show that $Y$ decreases. In particular $.34<p<.82$. Here
\[
 D^2=\frac{r^2+Y^2}{K(1+p^2)},\qquad
 \eta=\frac{1+r/(r^2+Y^2)}Y.
\]
The latter increases, and $D$ decreases. For detail, $-Y'/Y>.59$ on the range, as shown below. In the logarithmic derivative of $D$ the coefficient of $Y'/Y$ is $Y^2/(r^2+Y^2)+p^2/(1+p^2)\ge1$. The remaining terms are
\[
 \frac r{r^2+Y^2}-\frac{p^2}{(1+p^2)(1+r)}+
 \frac{1-2ar}{2K}<.59 .
\]
The first two sum to a nonpositive number since $Y^2\ge r(1+r)$, and the last bound is quadratic after clearing $K$.

On $[.60,.90]$ the loss $\Delta$ is increasing. Differentiation at the crossing gives
\[
 \Delta'=-(1-pY')\left(\frac{Y^2}{r(r^2+Y^2)}-L(Y/r)\right).
\]
Here $r(1+r^2/Y^2)L(Y/r)>1$, as follows from the endpoint bounds below. The expression increases in each argument on this rectangle. Indeed with $t=Y/r$ its derivative in $r$ is $(1+3/t^2)L(t)-1>0$ for $t>2.5$, and its derivative in $Y$ is positive by $2L(t)<t^2$.

\step{Ray estimates for $.37\le r\le.90$}
Each row of Table~\ref{tab:middle} uses $l\le r\le b$. The two $y$ columns bracket $Y$ at the respective endpoints from below with error less than $.004$. The remaining columns are an upper bound $S$ for $\sigma$, lower bounds on $\Delta,H$, upper bounds on $d,\eta$, a lower bound on $D$, and an upper bound $U$ for \eqref{raybound}.
\begin{center}\begin{minipage}{\linewidth}\centering
\small\refstepcounter{table}\label{tab:middle}\textbf{Table~\thetable.} Upper bounds $U$ for the normalized ray integral when $p=(1+r)/Y$.\par\smallskip
\small\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{rrrrrrrrrrr}\hline
$l$&$b$&$y_l$&$y_b$&$S$&$\Delta$&$H$&$d$&$\eta$&$D$&$U$\\\hline
.37&.45&3.942&3.588&.37&0&.357&.022&.289&4.263&1.04\\
.45&.50&3.588&3.401&.37&0&.361&.027&.307&4.113&1.08\\
.50&.55&3.401&3.231&.37&0&.363&.032&.326&3.976&1.12\\
.55&.575&3.231&3.152&.37&0&.366&.035&.336&3.911&1.14\\
.575&.60&3.152&3.075&.352&0&.368&.039&.346&3.847&1.156\\
.60&.625&3.075&3.002&.319&.004&.373&.043&.356&3.786&1.15\\
.625&.65&3.002&2.931&.291&.007&.377&.047&.366&3.726&1.15\\
.65&.68&2.931&2.849&.268&.011&.380&.053&.379&3.655&1.15\\
.68&.70&2.849&2.796&.244&.016&.385&.056&.388&3.609&1.13\\
.70&.73&2.796&2.719&.230&.020&.386&.063&.402&3.540&1.12\\
.73&.76&2.719&2.644&.211&.026&.390&.069&.417&3.471&1.10\\
.76&.80&2.644&2.547&.196&.031&.392&.079&.437&3.378&1.09\\
.80&.85&2.547&2.430&.178&.039&.393&.093&.465&3.262&1.07\\
.85&.90&2.430&2.318&.160&.047&.396&.108&.495&3.145&1.03\\\hline
\end{tabular}
\end{minipage}\end{center}
In every row $U$ is strictly smaller than the corresponding lower bound in Table~\ref{tab:central}. Thus the desired sign holds in this entire range.

\step{Verification of the columns}
For each endpoint $r$ the two substitutions give $G(r,y_r)>.0008$ and $G(r,y_r+.004)<-.0008$. Write $V=y_b$ and $W=y_l+.004$. The bound for $-Y'/Y$ follows by dividing
\[
 (1-b)/b^2+L(V/b)+l/(W^2+b^2)
 \quad\text{by}\quad .6762W^2-W\arctan(V/b)+1 .
\]
All these ratios exceed $.60$. The denominator bounds $-YG_Y$ from above, using that $.6762Y^2-Y\arctan(V/b)$ increases. For $l\ge .60$ the test $l(1+l^2/V^2)L(V/l)>1$ proves the asserted increase of $\Delta$.

For the positive lower bounds for $\Delta$, use the formula at $r=l$, $Y=y_l+.002$, $a=.33802$ and subtract $.0004$. This suffices since its partial derivative in $Y$ is $Y/(r^2+Y^2)-\arctan(Y/r)+aY$, of modulus below $.2$ on each of the endpoint brackets used. The $D,\eta$ columns follow at $r=b,Y=V$, using $.3381$ in $K$ for the lower bound on $D$. For $S<.37$ substitute $S$ into the right side of \eqref{clock} with $\gamma=.57723$, $a=.33804$. The result exceeds $1+1/l+\log l-.33802l$.

Take $C$ equal to the second entry in \eqref{raycurv}, which is smaller than the first here. To bound $H,d$, put $p_-=(1+l)/W$, $p_+=(1+b)/V$, $v=1/(1+b)$ and $w=1/(1+l)$. Then
\begin{align*}
 H_-&=.338+p_-^2\left[v(1-Sv-.09(1+2S)p_+^2)-.338\right],\\
 H_+&=.338+p_+^2\left[w(1-Sw)-.338\right],\\
 H_-&\le H\le H_+,\qquad d\le\frac{1-.338(1-p_+^2)/H_+}{3V}.
\end{align*}
These use the increasing quadratic in $1/(1+r)$ on the indicated interval and positivity of the bracket in $H_-$. Inserting the rounded columns into \eqref{raybound} gives $U$.

For example, in the row $[.575,.60]$, the formulas use $V=3.075$, $W=3.156$ and $S=.352$. They give $H>.368$, $d<.039$, $\eta<.346$, $D>3.847$. Without any positive lower estimate on $\Delta$, the upper bound is
\[
 \frac{\sqrt{2\pi/.368}}{3.847}\left(
 e^{.352\cdot.346^2/.736}+.039\sqrt{\frac{.352}{2\pi\cdot.368}}
 +\frac{3\cdot.039^2\cdot.352}{16\cdot.368}\right)<1.156,
\]
whereas the arc and segment give more than $1.165$.

\subsection{The remaining radii}\label{sec:endray}
\step{The range $0<r\le .37$}
Use $p=0$. The maximum of $R$ on this ray is independent of $r$ in location, since $\Rr z=-1$. We have
\[
 -R_\sigma''=a+\frac{2+\sigma(1-y^2)}{(1+y^2)^2}\ge a-\sigma/8>.291 .
\]
The root of $R'=\pi-\arctan y-y/(1+y^2)-ay=0$ lies in $(4.664,4.667)$. Hence $D>4.75$, $\eta<.21$. As $x$ increases the loss $\Delta$ increases with derivative $1+r$. At $r=.30$ the loss exceeds $.70$ and at $r=.37$ it exceeds $.11$, by substitution at $4.665$ with Taylor error below $.0001$. Use \eqref{raybound} with $S=.37$, $H=.291$ and $d=0$. The upper bound is $.16$ for $r\le .30$ and $.75$ for $.30\le r\le.37$. Both are below the respective lower bounds in Section~\ref{sec:circle}.

\step{The range $.9\le r\le1.6$}
Take $p=.89$ throughout. Strict concavity gives a unique ray maximum, whose location $Y$ is increasing in $x$ since $R'(y)$ has derivative $p$ in $x$. As a function of $x$, $\Delta$ is concave. Indeed $F(r)$ is the minimum over positive real arguments of an affine function of $x$ at each argument, and $\max_y\Rr F(-1+(p+\ii)y)$ is the supremum of affine functions. It therefore suffices to bound $\Delta$ from below at the endpoints.

At the radii $.90,.97,1.10,1.30,1.45,1.55,1.60$, respectively, the centers below locate $Y$ with error less than $.003$.
\[
 2.243,\quad2.187,\quad2.112,\quad2.039,\quad
 2.002,\quad1.982,\quad1.973 .
\]
One checks opposite signs of
$\Rr[(p+\ii)(x-1-\log z-1/z+az)]$
at each center plus and minus $.003$. The sign is positive at the lower endpoint.

Table~\ref{tab:end} uses $V\le Y\le W$ on each interval $l\le r\le b$.
\begin{center}\begin{minipage}{\linewidth}\centering
\small\refstepcounter{table}\label{tab:end}\textbf{Table~\thetable.} Upper bounds $U$ for the normalized ray integral when $p=.89$.\par\smallskip
\small\setlength{\tabcolsep}{3.6pt}\renewcommand{\arraystretch}{1.17}
\begin{tabular}{rrrrrrrrrrr}\hline
$l$&$b$&$V$&$W$&$S$&$\Delta$&$H$&$d$&$\eta$&$D$&$U$\\\hline
.90&.97&2.184&2.246&.146&.061&.400&.126&.535&2.906&.98\\
.97&1.10&2.109&2.190&.131&.058&.411&.132&.554&2.891&.95\\
1.10&1.30&2.036&2.115&.109&.044&.429&.137&.575&2.945&.94\\
1.30&1.45&1.999&2.042&.088&.032&.448&.141&.585&3.076&.91\\
1.45&1.55&1.979&2.005&.078&.023&.457&.143&.591&3.092&.95\\
1.55&1.60&1.970&1.985&.072&.019&.463&.144&.594&3.057&.98\\\hline
\end{tabular}
\end{minipage}\end{center}
Here again $S$ follows from \eqref{clock}. Evaluate $-R$ at the listed centers to bound the endpoint losses, subtracting $.0001$ for displacement since $|R''|<2$ on these brackets and $R'(Y)=0$. Take
\[
 C=\min\{.4,(p/W)(1-S/(pV)-.09(1+2S)p^2)\},\quad
 H=.338(1-p^2)+C.
\]
This respects \eqref{raycurv}. Use $d\le C/(3VH)$. In $D$ use $|Z|^2\ge(pV-1)^2+V^2$ and the maximum of $1-r+.3381r^2$ at the two endpoints of the row. In $\eta$ use
\[
 \eta\le\frac{(1+p^2)V-p}{(pV-1)^2+V^2},
\]
since the ratio decreases over the relevant heights. In particular the entire ray costs less than one, as required.

\begin{proof}[Conclusion of the proof of Theorem~\ref{sign}]
If a last zero existed, its parameters would satisfy the two restrictions in Appendix~\ref{sec:mom}. For $r\ge1.6$ the first contour of Section~\ref{sec:arc} gives a strictly positive integral. For $r<1.6$ the normalized contribution to $-1$ from Section~\ref{sec:circle} strictly exceeds the absolute contribution of the ray, by Sections~\ref{sec:middle} and~\ref{sec:endray}. Thus $I>0$ in all cases. The identity $I=\pi\sqrt n\,e^{-TF(r)}p_{\lambda_0,T}(X)$ contradicts the choice of the zero. This proves \eqref{eq:sign}. Gaussian convolution and the necessary bound in Section~\ref{sec:bilateral} complete the proof.
\end{proof}

\subsection{Details of the scalar estimates}\label{sec:numbers}
The proof uses inequalities for continuous ranges. The following details specify rational ways to check the scalar estimates, including the constants in the tables, without evaluating the inverse integral.

\step{Logarithms and angles}
For a positive argument write $x=2^k b$ with $1\le b\le2$. With $w=(b-1)/(b+1)$ use
\[
 0\le\log b-2\sum_{j=0}^{m-1}\frac{w^{2j+1}}{2j+1}
 \le \frac{2w^{2m+1}}{(2m+1)(1-w^2)}.
\]
Use the same formula at $b=2$. For $\arctan$ use the complementary angle for arguments above one and, on $[0,1]$, subtract $\pi/4$ for arguments larger than $1/2$, using $(v-1)/(1+v)$. The alternating series then has error at most $2^{-2m-1}/(2m+1)$ after $m$ terms. For instance $m=12$ suffices in these reductions. One may use $3.14159265<\pi<3.14159266$, obtained from $\pi/4=4\arctan(1/5)-\arctan(1/239)$.

For the fixed angles $.86$ and $1.2$, the alternating sine and cosine series through degrees 13 and 12 have errors below $10^{-8}$. The exponential inequalities in the Gaussian bounds can be checked by the positive Taylor sum through degree 12 on $[0,1]$, with remainder at most $3/13!$, followed by squaring after halving the argument as needed. For negative arguments take reciprocals. Square root bounds can be checked by squaring positive sides. For the Euler constant, the usual harmonic sum bounds give
\[
 \gamma<\sum_{k=1}^{10}\frac1k-\log 10-\frac1{20}+\frac1{1200}<.57723 .
\]
The first inequality follows by differencing the same expression at consecutive integers and using the positive series for $\log((1+w)/(1-w))$ with $w=1/(2n+1)$.

\step{An endpoint substitution}
For instance, at $r=.60$, $Y=3.075$ or $3.079$, use
\[
 L(Y/r)=\tfrac12\log(1+(Y/r)^2),\qquad
 \arctan(Y/r)=\pi/2-\arctan(r/Y).
\]
With $a=.33804$ in the first test and $.33802$ in the second, one obtains $G(.60,3.075)>.0022$ and $G(.60,3.079)<-.0013$. At the midpoint the lower loss estimate before subtracting $.0004$ is greater than $.0048$. These are substitutions in elementary functions at rational arguments. Between the indicated radii the estimates follow from the monotonicity and convexity arguments above.

\step{Hermite constants}
For a direct check of the interpolant of Section~\ref{sec:moments}, write $f(v)=2v(v-1)\log v$, $s=2/5$, $t=29/20$, $b=t-s$ and $m=(f(t)-f(s))/b$. In the variable $z=v-s$ the four coefficients in increasing order are
\[
 f(s),\qquad f'(s),\qquad
 \frac{3m-2f'(s)-f'(t)}b,\qquad
 \frac{f'(s)+f'(t)-2m}{b^2}.
\]
Expansion in $v$ gives the bounds used there.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} Daniel Kmita received support from a CAPES scholarship (Brazil). Carlos Lizama received support from ANID through FONDECYT grant 1260057 (Chile).\par
\smallskip
\noindent\textbf{Competing interests.} The authors declare that they have no competing interests.\par
\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed in this study.\par
\smallskip

\end{document}